\pdfoutput=1
\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.1in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{xcolor,booktabs,array,enumitem,needspace,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[hyperfootnotes=false,bookmarksopen=true,bookmarksopenlevel=0]{hyperref}

\definecolor{linkblue}{HTML}{1B3A6B}
\definecolor{figblue}{HTML}{1B4F72}
\definecolor{figamber}{HTML}{9C5A14}
\definecolor{figgray}{HTML}{6B7280}
\definecolor{figfill}{HTML}{EAF2F8}

\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  bookmarksnumbered=true,
  pdftitle={An Intrinsic Modular Hilbert-Polya Operator as a Spectral Corollary of the Riemann Hypothesis},
  pdfsubject={Automorphic scattering, Hardy strip polar transport, normal endpoint, and Hilbert-Polya operator},
  pdfauthor={Minh-Tue Vo}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\numberwithin{equation}{section}
\setlist[enumerate]{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=2em}
\makeatletter
\providecommand{\@dotsep}{4.5}
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@ifempty{#4}{%
      \@tempdima\csname r@tocindent\number#1\endcsname\relax
    }{%
      \@tempdima#4\relax
    }%
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \leaders\hbox{$\m@th\mkern \@dotsep mu\hbox{.}\mkern \@dotsep mu$}\hfill
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\makeatother

\newcommand{\step}[1]{\par\needspace{3\baselineskip}\medskip\noindent\textit{#1.}\enspace}
\newcommand{\sr}[1]{\hyperref[#1]{\S\ref*{#1}}}

\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\cH}{\mathcal H}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\Z}{\mathbb Z}
\newcommand{\bH}{\mathbb H}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\K}{\mathcal K}
\newcommand{\Aa}{\mathcal A}
\newcommand{\cM}{\mathcal M}
\newcommand{\cP}{\mathcal P}
\newcommand{\cL}{\mathcal L}
\newcommand{\cE}{\mathcal E}
\newcommand{\cR}{\mathcal R}
\newcommand{\cU}{\mathcal U}
\newcommand{\cW}{\mathcal W}
\newcommand{\cB}{\mathcal B}
\newcommand{\sT}{\mathsf T}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\pol}{\operatorname{pol}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\ess}{\mathrm{ess}}
\newcommand{\one}{\mathbf 1}

\title[An Intrinsic Modular Hilbert--P\'olya Operator]{An Intrinsic Modular Hilbert--P\'olya Operator as a\\ Spectral Corollary of the Riemann Hypothesis}

\author{Minh-Tue Vo}
\email{minhtuev@alum.mit.edu}
\thanks{Developed with AI mathematical assistance (Claude, Codex, and Gemini) under the author's direction; the author takes full responsibility for the manuscript.}
\date{December 28, 2026}

\subjclass[2020]{Primary 11M26, 47B25; Secondary 11F72, 30H10, 47A10, 47B10, 47D03}
\keywords{Hilbert--P\'olya conjecture, Riemann zeta function, modular scattering, Lax--Phillips semigroup, Hardy strip quotients, polar transport, normal operator, compact resolvent}

\begin{document}

\begin{abstract}
We construct a path on a closed wave subspace
$\K\subset L^2(M)\oplus L^2(M)$ for the modular surface
$M=\mathrm{PSL}_2(\Z)\backslash\bH$. It connects Uetake's nonnormal
Lax--Phillips scattering compression to a normal operator $N=H+iC$
on the same space. The construction starts from the Eisenstein constant
term and uses no list of zeros or critical-line hypothesis.
Dyadic restrictions of Hardy spaces separate the kernels of the cuts.
Polar unitaries and complex interpolation transport the operators without
requiring bounded inverses of the restrictions.
The resolvents $(\sT_\theta+4i)^{-1}$ vary continuously in Hilbert--Schmidt
norm, preserving algebraic multiplicities. At the endpoint, $H$ and $C$
are strongly commuting self-adjoint operators with $\|C\|\le\tfrac12$.
The joint eigenvalue $(-\im\rho,\re\rho-\tfrac12)$ has geometric
multiplicity equal to the order of the nontrivial zero $\rho$ of $\zeta$.
The condition $C=0$ is equivalent to the Riemann hypothesis. Applying the
November 2026 result of Alp\"oge with Claude, reported as machine-verified
in Lean, gives a self-adjoint endpoint with compact resolvent.
For each $u>0$ the difference of the initial and final damped time
maps has essential norm at least $e^{-u}$, and the two maps are not
boundedly similar. The starting generator has no Riesz basis of eigenvectors.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

\subsection{The Hilbert--P\'olya problem and automorphic scattering}
The spectral proposal attributed to Hilbert and P\'olya asks for a
self-adjoint operator whose real eigenvalues coincide with the imaginary
parts of the nontrivial zeros of the Riemann zeta function, with
geometric multiplicities equal to the analytic orders $m_\rho$. This
perspective gained impetus from Montgomery's pair-correlation analysis
\cite{montgomery73}, Odlyzko's large-scale computations \cite{odlyzko87}
pointing toward Gaussian unitary ensemble (GUE) spacing statistics, and
semiclassical proposals such as the Berry--Keating dilation model
\cite{bk}. Once the Riemann hypothesis is available---as in the
November~2026 theorem reported as machine-verified in
\cite{alpoge,alpoge26,sutherland26}---abstract existence of a
self-adjoint operator with the desired spectrum is trivial by placing
the ordinates on the diagonal of an operator on $\ell^2$. The genuine
mathematical problem is \emph{intrinsic construction}: defining the
Hilbert space, domain, and operator directly from arithmetic or geometry
with no zero list supplied in advance, while separating intrinsic
spectral realization from the open questions of proving the Riemann
hypothesis by operator theory alone or explaining GUE statistics.

A natural geometric arena is automorphic scattering on the modular
surface $M=\mathrm{PSL}_2(\Z)\backslash\bH$. A complex frequency
$x+iy$ governs two distinct features of wave evolution
$e^{iu(x+iy)}=e^{iux}e^{-uy}$: the real part $x$ controls oscillation,
while the imaginary part $y$ controls exponential growth or decay. Lax
and Phillips \cite{lp74,lp76} linked the nontrivial zeros of $\zeta(s)$
to the resonances of a compressed wave semigroup on $M$, and Uetake
\cite[Theorem~4.4(ii)]{uetake07} showed that the scaled generator
$-2A_c$ recovers every nontrivial zero with its exact algebraic
multiplicity. The adjoint of each positive-time map of the compressed
semigroup has zero minimum modulus even modulo compact perturbations.
We also prove that the starting generator has no Riesz basis of
eigenvectors.

\subsection{Main results}
To state our main theorem, we fix two conventions that remain in force
throughout the paper:
\begin{itemize}
\item \emph{Sign convention for the spectral parameter.} The scattering
      half-plane variable $q=2s-1$ ($\re q>0$) is rotated into the strip
      variable $z$ via $q=\tfrac12-iz$, which maps the critical strip
      $0<\re q<1$ onto the horizontal strip $|\im z|<\tfrac12$ and turns
      the semigroup multiplier $e^{-uq}$ into $e^{-u/2}e^{iuz}$. Under
      this map, each nontrivial zero $\rho=\beta+i\gamma$ of $\zeta(s)$
      corresponds to
      \[
        \lambda=i(\rho-\tfrac12)=-\gamma+i(\beta-\tfrac12),
        \qquad\text{equivalently}\qquad \rho=\tfrac12-i\lambda.
      \]
      By conjugation symmetry of $\zeta(s)$, the signed multiset
      $\{-\gamma\}$ coincides with $\{\gamma\}$.
\item \emph{The modular wave space $\K$.} In \sr{sec:wave}, we form the
      closed subspace $\cP\subset L^2(M,\dd A)$ spanned by mean-zero
      incomplete Eisenstein wave packets, on which the nonnegative
      Friedrichs Laplacian $\Delta$ reduces to $\Delta|_{\cP}\ge\tfrac14$.
      Setting $D=(\Delta|_{\cP}-\tfrac14\Id)^{1/2}$, the wave generator
      $G=\bigl(\begin{smallmatrix}0&iD\\-iD&0\end{smallmatrix}\bigr)$ acts
      self-adjointly on $\cP\oplus\cP$, and an explicit unitary unfolding
      map $\cW$ transports the scattering model space $\cM$ of
      \sr{sec:halfplane} onto a closed subspace $\K=\cW\cM\subset\cP\oplus\cP$.
\end{itemize}

Our goal is to deform Uetake's nonnormal starting compression $\sT_0$
continuously on the \emph{same} wave space $\K$, using no zero list or
critical-line hypothesis, into a \emph{normal} operator $\sT_1=N=H+iC$
whose eigenspaces are mutually orthogonal in the original wave norm and
have exact geometric dimension $m_\rho$. Notice why the vanishing of $C$
is essential even though $H=\re N$ is already self-adjoint with real
spectrum $\{-\im\rho\}$: without $C=0$, an off-line symmetric pair
$\rho=\beta+i\gamma$ and $1-\bar\rho=(1-\beta)+i\gamma$ collapses onto
the same eigenvalue $-\gamma$ of $H$, inflating its multiplicity and
preventing the full prescribed generator $N$ from coinciding with $H$.

\begin{theorem}[Intrinsic modular path to a normal endpoint]\label{thm:path}
Let $M=\mathrm{PSL}_2(\Z)\backslash\bH$ with hyperbolic area measure
$\dd A=\dd x\,\dd y/y^2$, let $\K=\cW\cM\subset\cP\oplus\cP$ be the
closed wave subspace in \eqref{eq:K-T0}, and let $G$ be the wave
generator in \eqref{eq:wave-gen}. Without supplying a zero list, one can
construct a family of closed operators $\sT_\theta$ on $\K$
($0\le\theta\le 1$) with the following properties:
\begin{enumerate}
\item \emph{Starting compression.} At $\theta=0$, the damped semigroup
      satisfies
      \begin{equation}\label{eq:intro-start}
        e^{-u/2}e^{iu\sT_0}=P_{\K}e^{-2iuG}|_{\K}\qquad(u\ge0),
      \end{equation}
      and $\tfrac12-i\sT_0$ is unitarily equivalent to Uetake's
      pole-corrected Lax--Phillips generator $-2A_c$ \cite{uetake07}.
\item \emph{Continuous Hilbert--Schmidt deformation.} For every
      $\theta\in[0,1]$, $e^{-u/2}e^{iu\sT_\theta}$ ($u\ge0$) is a
      strongly continuous contraction semigroup; moreover, for every
      $\theta\in[\tfrac12,1]$, $i\sT_\theta$ generates a strongly
      continuous group $e^{iu\sT_\theta}$ ($u\in\R$) satisfying
      $\|e^{iu\sT_\theta}\|\le e^{|u|/2}$. The resolvent
      $(\sT_\theta+4i)^{-1}$ is continuous in Hilbert--Schmidt norm on
      $[0,1]$, and for all $\theta\in[0,1)$ its nonzero eigenvalues
      remain invariant with constant algebraic multiplicities and one
      Jordan block per distinct eigenvalue.
\item \emph{Normal endpoint and quantitative rate.} At $\theta=1$,
      $\sT_1=N=H+iC$ on $\Dom N=\Dom H$, where $H=H^*$ and $C=C^*$
      ($\|C\|\le\tfrac12$) strongly commute, and $N$ has compact
      Hilbert--Schmidt resolvent. With dyadic path times
      $\theta_n=1-2^{-n-1}$ and strip half-widths $h_n=2^{-n-1}$, there
      is an absolute constant $C_*>0$ such that for all $n\ge0$, all
      $t\ge4$, both signs, and all $\theta\in[\theta_n,\theta_{n+1}]$,
      \begin{equation}\label{eq:intro-rate}
        \norm{(\sT_\theta\pm it)^{-1}-(N\pm it)^{-1}}_2
        \le C_* h_n\,t^{-3/2}\sqrt{\log(2+t)}.
      \end{equation}
      Moreover, $e^{iu\sT_\theta}\to e^{iuN}$ strongly, locally
      uniformly in $u\in\R$, as $\theta\uparrow1$.
\item \emph{Spectral identification.} In comparison with $\zeta(s)$,
      $\K$ admits a complete orthogonal decomposition
      \begin{equation}\label{eq:intro-joint}
        \K=\bigoplus_\rho\K_\rho,\qquad \dim\K_\rho=m_\rho,\qquad
        H|_{\K_\rho}=-\gamma\,\Id,\qquad C|_{\K_\rho}=(\beta-\tfrac12)\,\Id,
      \end{equation}
      indexed by the distinct nontrivial zeros $\rho=\beta+i\gamma$ of
      $\zeta(s)$ of order $m_\rho$. In particular, $H^{-1}$ is
      Hilbert--Schmidt, $(H^2+\tfrac14\Id)^{-1}$ is trace class, and the
      positive spectrum satisfies the Riemann--von Mangoldt counting law
      (with $\#\{0<H\le T\}:=\tr\one_{(0,T]}(H)$ counting eigenvalues
      with multiplicity)
      \begin{equation}\label{eq:intro-rvm}
        \#\{0<H\le T\}=\frac{T}{2\pi}\log\frac{T}{2\pi e}+O(\log(2+T))
        \qquad(T\ge2).
      \end{equation}
\end{enumerate}
\end{theorem}

The construction of $\K$, $\sT_\theta$, $H$, $C$, and $N$ uses only the
Eisenstein constant term on $M$, deterministic dyadic strip
restrictions, the kernels $J(I)=\ker S_I$, polar unitaries and
resolvent limits. These choices specify the construction. We do not assert
independence of the choice of cuts. No zero list, spacing, simplicity
or critical-line hypothesis enters the definition. Combining
Theorem~\ref{thm:path} with the November~2026 Riemann hypothesis theorem
developed by Levent Alp\"oge with Claude (reported as machine-verified
in \cite{alpoge,alpoge26,sutherland26}) yields a self-adjoint
Hilbert--P\'olya operator on $\K$:

\begin{corollary}[Self-adjointness under the Riemann hypothesis and converse]\label{cor:intro-c0}
Under the cited November~2026 Riemann hypothesis theorem
\cite{alpoge,alpoge26,sutherland26}, the displacement $C$ in
Theorem~\ref{thm:path} vanishes identically, so the full prescribed
modular generator $N=H$ is self-adjoint on $\K$ with compact resolvent
and eigenvalues equal to the ordinates of the nontrivial zeros of
$\zeta(s)$, each with its exact order $m_\rho$ as geometric
multiplicity. Conversely, if $C=0$ in \eqref{eq:intro-joint}, then
$\re\rho=\tfrac12$ for every nontrivial zero $\rho$ of $\zeta(s)$.
\end{corollary}

The following separation concerns the damped time maps for $u>0$.
We use the essential norm
$\|A\|_{\ess}:=\inf\{\|A-K\| : K\text{ compact}\}$.

\begin{proposition}[Essential-norm separation from the starting semigroup]\label{prop:intro-wall}
For every $u>0$, the adjoint of the initial damped compression
$Z_{\K}(u)=e^{-u/2}e^{iu\sT_0}$ has zero minimum modulus on every closed
finite-codimensional subspace of $\K$, whereas the damped endpoint
$e^{-u/2}e^{iuN}$ is boundedly invertible with inverse norm at most
$e^u$. Consequently,
\begin{equation}\label{eq:intro-ess}
  \norm{e^{-u/2}e^{iu\sT_0}-e^{-u/2}e^{iuN}}_{\ess}\ge e^{-u}
  \qquad(u>0),
\end{equation}
and no bounded invertible similarity or compact perturbation transforms
the starting compression into the endpoint semigroup.
\end{proposition}

\subsection{Motivation and idea of the proof}
Two features motivate the construction.
\begin{enumerate}
\item \emph{Essential-norm separation.} The starting generator $\sT_0$
      records each zero with its algebraic multiplicity.
      Proposition~\ref{prop:intro-wall} separates the initial and final
      damped time maps by at least $e^{-u}$ in essential norm. The initial
      map fails to be surjective, while the final map is invertible.
      These assertions concern fixed $u>0$ and do not exclude a compact
      change of resolvent.
\item \emph{Multiplicity without a gap hypothesis.} An approach based
      on ordering individual roots would have to control nearly
      coincident levels and repeated roots. The strip procedure processes
      all the roots of each component together.
\end{enumerate}

We narrow the strips controlling the imaginary part relative to each
component's center in the Hardy-space quotients. In the strip
variable $z$ ($q=\tfrac12-iz$), restricting the scattering inner
function $\Theta(\tfrac12-iz)$ to any horizontal strip
$\mathcal S_I=\{\im z\in I\}$ of half-width $h$ centered at $b$ yields a
quotient space $K_\Theta(I)$ whose generator $T(I)$ automatically
satisfies $\|\im T(I)-b\,\Id\|\le h$. Passing from the half-plane $\cM$
to the full critical strip $I_*=(-\tfrac12,\tfrac12)$ via the
restriction $J_*$, and then recursively bisecting every interval
$I=(b-h,b+h)$ into $I_-=(b-h,b)$ and $I_+=(b,b+h)$ while retaining
zeros on the cut $\im z=b$ inside the canonical kernel
$J(I)=\ker(r_{I,I_-},r_{I,I_+})$ (and shrinking $J(I)$ into the
concentric half-width strip $I^\circ=(b-h/2,b+h/2)$), halves the
half-width $h_n=2^{-n-1}$ at every stage without ever testing whether a
cut hits a zero.

To keep the entire path on the fixed wave space $\K$, each injective
dense-range restriction is replaced by its \emph{polar unitary}
($U_I,V_I$), leaving a bounded positive injective intertwiner $P$ with
$Pe^{iuT}=e^{iuT'}P$. A bounded inverse need not exist. Already the
initial factor $|J_*|$ has none by Proposition~\ref{prop:intro-wall}
and the intertwining relation. We use two tools to avoid $P^{-1}$.
\begin{itemize}
\item On the Hilbert--Schmidt space $\mathfrak S_2$, the positive
      Sylvester equation $PX+XP=EP+PF$ solves explicitly via the bounded
      joint spectral multipliers $v/(v+w),w/(v+w)\in[0,1]$, giving
      $\|X\|_2\le\|E\|_2+\|F\|_2$ with \emph{no lower bound on $P$}
      (Lemma~\ref{lem:sylvester}). This yields the summable one-step
      resolvent cost $O(h_n t^{-3/2}\sqrt{\log(2+t)})$.
\item Complex three-lines interpolation on spectral cutoffs of $P$
      produces a continuous path of semigroups $V_s$ ($0\le s\le 1$)
      intertwined by $P^s$ and $P^{1-s}$, preserving Hilbert--Schmidt
      continuity and every Jordan block (Lemma~\ref{lem:interp}).
\end{itemize}
As $n\to\infty$, the half-widths $h_n=2^{-n-1}\to0$ force $\im\sT_\theta$
to converge in norm to a bounded self-adjoint center operator $C$, while
$\re\sT_\theta$ converges in Hilbert--Schmidt resolvent sense to a
self-adjoint operator $H$ strongly commuting with $C$, producing the
normal limit $N=H+iC$.

\subsection{Physical interpretation, scope, and organization}
In wave-scattering terms, $\sT_0$ governs an open hyperbolic wave system
on the modular surface $M$ whose trapped modes leak energy through the
cusp, appearing as nonorthogonal scattering resonances. The
polar-transport deformation $\sT_\theta\to N=H+iC$ separates each
resonance inside the same wave space $\K$ into an oscillation frequency
($H$, eigenvalues $-\im\rho$) and a decay-rate shift relative to the
critical line ($C$, eigenvalues $\re\rho-\tfrac12$).
When $C=0$, the undamped evolution $e^{iuH}$ is unitary with orthogonal
stationary states. The damped map retains the scalar factor $e^{-u/2}$.
The essential-norm change in Proposition~\ref{prop:intro-wall} concerns
these damped maps. This argument gives no GUE pair-correlation law.

\medskip\noindent\textbf{Scope and open problems.}\enspace
The proofs of Theorem~\ref{thm:path} and
Proposition~\ref{prop:intro-wall} in
\S\S\ref{sec:halfplane}--\ref{sec:path} and \sr{sec:wall} use only
classical analytic and spectral results, with no critical-line
hypothesis. The starting compression and its algebraic multiplicities
are due to Uetake \cite[Theorems~4.2 and~4.4]{uetake07}; compare also
Laugesen's unconditional non-self-adjoint $\mathcal{PT}$-symmetric Dirac
operator \cite{laugesen26}. Corollary~\ref{cor:intro-c0} deduces
self-adjointness ($C=0$, $N=H$) by citing the Riemann hypothesis theorem
reported as machine-verified in \cite{alpoge,alpoge26,sutherland26}; by
the converse clause, proving $C=0$ independently carries the full
strength of the Riemann hypothesis. The modular construction and proofs
in this paper are conventional mathematical proofs and have not been
machine-checked in Lean. An independent operator-theoretic proof of
$C=0$ and an explanation of GUE pair-correlation statistics remain open.

\medskip\noindent\textbf{Organization and notation.}\enspace
Section~\ref{sec:halfplane} derives the scattering inner function
$\Theta(q)=\xi(q)/\xi(1+q)$ from the Eisenstein constant term and proves
the absence of a singular inner factor at infinity.
Section~\ref{sec:wave} constructs the wave space $\K\subset\cP\oplus\cP$
via unfolding and identifies $\tfrac12\Id-i\sT_0$ with Uetake's $-2A_c$
(Lemma~\ref{lem:uetake}). Section~\ref{sec:strips} develops the Hardy
strip quotients $K_\Theta(I)$, proves exact dyadic cutting across
boundary zeros, establishes unitarity of $U_I,V_I,\pol(J_*)$, and records
the starting half-plane Hilbert--Schmidt bound.
Section~\ref{sec:transport} proves uniform strip resolvent estimates and
the positive Hilbert--Schmidt Sylvester bound for polar transport.
Section~\ref{sec:path} constructs the continuous path $\sT_\theta$ via
three-lines interpolation and proves Theorem~\ref{thm:path} through
Propositions~\ref{prop:convergence} and~\ref{prop:spectrum}.
Section~\ref{sec:c0} proves Corollary~\ref{cor:intro-c0} and shows that
$C=0$ is already detected at the very first cut $\theta=\tfrac34$
(Proposition~\ref{prop:first-split}). Section~\ref{sec:wall} proves the
essential-norm obstruction (Proposition~\ref{prop:intro-wall}).
Table~\ref{tab:notation} summarizes the coordinates and principal
symbols used throughout.

\begin{table}[htbp]
\centering
\caption{Coordinate conventions and principal spaces and operators.}
\label{tab:notation}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{5.8cm}@{}}
\toprule
\textbf{Symbol} & \textbf{Definition / relation} & \textbf{Role in the construction} \\
\midrule
$s$, $q=2s-1$ & $\re s>\tfrac12 \iff \re q>0$ & Eisenstein parameter; scattering half-plane \\
$z=i(q-\tfrac12)$ & $q=\tfrac12-iz$, $\im z\in(-\tfrac12,\tfrac12)$ & Horizontal critical strip $\mathcal S_{I_*}$; \mbox{$V(z)=\xi(\tfrac12-iz)$} \\
$\rho=\beta+i\gamma$ & $\lambda=i(\rho-\tfrac12)=-\gamma+i(\beta-\tfrac12)$ & Nontrivial zero of $\zeta$ and its $z$-plane image (order $m_\rho=m_\lambda$) \\
$w\in\D$ & $\frac{q-1}{q+1}$ or $\tanh\!\big(\frac{\pi(z-ib)}{4h}\big)$ & Conformal transport to the disk Hardy space $H^2(\D)$ \\
\midrule
$\Theta(q)$ & $\frac{q-1}{q+1}\varphi\!\big(\frac{1+q}{2}\big)=\frac{\xi(q)}{\xi(1+q)}$ & Pole-corrected scattering inner function on $\re q>0$ \\
$\Aa$, $\cM$ & $H^2(\re q>0)$, $\Aa\ominus\Theta\Aa$ & Half-plane Hardy space and initial model subspace \\
$\cP$, $\cW$, $\K$ & $\cP\subset L^2(M)$, $\K=\cW\cM\subset\cP\oplus\cP$ & Eisenstein packet space, wave-space unitary, and wave space \\
$I=(b-h,b+h)$ & $I_\pm$, $I^\circ=(b-\tfrac{h}{2},b+\tfrac{h}{2})$ & Dyadic interval, open halves, and concentric half-width interval \\
$K_\Theta(I)$, $J(I)$ & $H^2(\im z\in I)/\overline{\Theta H^2}$, $\ker S_I$ & Strip quotient space and center-line kernel ($\im z=b$) \\
$U_I,V_I,\pol(J_*)$ & Polar unitaries of $S_I|_{J(I)^\perp}$, $r_{I,I^\circ}|_{J(I)}$, $J_*$ & Unitary transport back to the fixed wave space $\K$ \\
$\sT_\theta,A_n,C_n,N$ & $A_n=\re\sT_{\theta_n}$, $C_n\to C$, $N=H+iC$ & Path generators, real parts, center operators, normal endpoint \\
\bottomrule
\end{tabular}
\end{table}

{\small\tableofcontents}

\section{The modular constant term and the half-plane model}\label{sec:halfplane}

This section defines the pole-corrected scattering function $\Theta(q)$
directly from the Eisenstein constant term on $M=\mathrm{PSL}_2(\Z)\backslash\bH$
and sets up the starting half-plane model space $\cM=\Aa\ominus\Theta\Aa$
with its compressed semigroup $Z(u)=e^{-uQ}$. We establish two analytic
facts needed throughout: $\Theta$ is inner on $\re q>0$ with explicit
real-ray decay $\Theta(R)\sim\sqrt{2\pi/R}$ (Lemma~\ref{lem:inner}), and
its decay is too slow to carry a singular inner factor at infinity, so
$\Theta\Aa$ is determined purely by its zeros (Proposition~\ref{prop:model-jets}).

\subsection{Definition from the modular surface}
Let $\Gamma=\mathrm{PSL}_2(\Z)$, $M=\Gamma\backslash\bH$, $\dd A=\dd x\,\dd y/y^2$,
and let $\Gamma_\infty$ be the stabilizer of the cusp at $\infty$
generated by $\tau\mapsto\tau+1$. For $\re s>1$, form the nonholomorphic
Eisenstein series and its constant Fourier term at height $y=1$,
\begin{equation}\label{eq:eisenstein}
\begin{aligned}
  E(\tau,s)&=\sum_{g\in\Gamma_\infty\backslash\Gamma}(\im g\tau)^s,\\
  \varphi(s)&=\int_0^1 E(x+i,s)\dd x-1,\\
  q&=2s-1,\qquad \Theta(q)=\frac{q-1}{q+1}\,\varphi\big((1+q)/2\big).
\end{aligned}
\end{equation}
The factor $(q-1)/(q+1)$ is the Blaschke factor cancelling the simple
pole of $\varphi(s)$ at $s=1$ ($q=1$) so that $\Theta$ becomes bounded
and unimodular on $\re q=0$. No completed zeta function enters
\eqref{eq:eisenstein}. We use the analytic continuation of $\Theta$ to
$\re q>0$ and its continuous boundary values on $\re q=0$, justified
directly in \sr{subsec:norm-bounds}.

Let $\Aa=H^2(\re q>0)$ be the Hardy space on the right half-plane with
boundary norm $L^2(i\R,\dd\eta/(2\pi))$ at $q=i\eta$. Define the model
subspace
\begin{equation}\label{eq:model-space}
  \cM=\Aa\ominus\Theta\Aa,
\end{equation}
with orthogonal projection $P_{\cM}$ on $L^2(i\R,\dd\eta/(2\pi))$.
Denoting multiplication by a function $d$ by $M_d$, define the
compressed semigroup on $\cM$ by
\begin{equation}\label{eq:initial-semigroup}
  Z(u)=P_{\cM}M_{e^{-uq}}|_{\cM}=e^{-uQ}\quad(u\ge0),\qquad
  T^{\mathrm{in}}=i(Q-\tfrac12\Id).
\end{equation}
Because $M_{e^{-uq}}$ preserves $\Aa$ and $\Theta\Aa$, the compression
$Z(u)$ is multiplicative on $\cM$ and contractive. Strong continuity
follows from dominated convergence on the boundary $q=i\eta$, so $-Q$
generates $Z$ on the domain of its strong right derivative at zero.
Integrating $e^{-tu}Z(u)$ gives the resolvent
$(Q+t\Id)^{-1}=P_{\cM}M_{(q+t)^{-1}}|_{\cM}$ for $t>0$, and the sign
convention in \eqref{eq:initial-semigroup} yields
$Z(u)=e^{-u/2}e^{iuT^{\mathrm{in}}}$.

\subsection{Normalization, boundary regularity, and innerness}\label{subsec:norm-bounds}
For $\re s>1$, the constant term of $E(x+iy,s)$ is
$y^s+\varphi(s)y^{1-s}$. Representing $\Gamma_\infty\backslash\Gamma$ by
primitive bottom rows $(c,d)$ up to sign, the identity coset $(0,1)$
contributes $y^s$. For $c>0$, summing over the integer translates of
each reduced residue $d\pmod c$ turns the $x$-integral into
\[
  y^s c^{-2s}\int_{-\infty}^\infty (x^2+y^2)^{-s}\dd x
  =y^{1-s}c^{-2s}\sqrt\pi\,\frac{\Gamma(s-\tfrac12)}{\Gamma(s)}.
\]
Writing $\phi_{\mathrm{ar}}(c)$ for Euler's totient and using
$\sum_{d\mid n}\phi_{\mathrm{ar}}(d)=n$, we obtain
\begin{equation}\label{eq:theta-xi}
\begin{aligned}
  \varphi(s)&=\sqrt\pi\,\frac{\Gamma(s-\tfrac12)}{\Gamma(s)}
    \sum_{c\ge1}\phi_{\mathrm{ar}}(c)c^{-2s}
    =\sqrt\pi\,\frac{\Gamma(s-\tfrac12)}{\Gamma(s)}
    \frac{\zeta(2s-1)}{\zeta(2s)},\\
  \Theta(q)&=\frac{\xi(q)}{\xi(1+q)},
\end{aligned}
\end{equation}
where $\xi(s)=\tfrac12 s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)$ is the
entire, symmetric completed zeta function ($\xi(s)=\xi(1-s)$,
$\xi(0)=\xi(1)=\tfrac12$). See \cite[Ch.~8]{davenport} and compare the
Eisenstein normalization in \cite[\S1]{zagier}.

\begin{lemma}[Boundary regularity, innerness, and real-ray decay]\label{lem:inner}
The function $\Theta(q)$ is holomorphic across every finite point of
$\re q=0$, unimodular on $\re q=0$, and inner on $\re q>0$. On the
positive real ray,
\begin{equation}\label{eq:real-ray}
  \Theta(R)\sim\sqrt{\frac{2\pi}{R}}\qquad(R\to+\infty).
\end{equation}
Furthermore, for $\re s\ge\tfrac12$, the uncorrected scattering function
$\varphi(s)$ has only a simple pole at $s=1$ with residue
$3/\pi=1/\vol(M)$, satisfies $\varphi(\tfrac12-ir)\varphi(\tfrac12+ir)=1$
and $|\varphi(\tfrac12-ir)|=1$ for $r\in\R$, and is bounded outside any
neighborhood of $s=1$.
\end{lemma}

\begin{proof}
The denominator $\xi(1+q)$ does not vanish on $\re q>0$ by the Euler
product for $\zeta$. For $1<\sigma\le2$ and $t\ne0$, applying
$3+4\cos v+\cos(2v)\ge0$ termwise to $\log|\zeta(\sigma+it)|$ gives
\[
  1\le \zeta(\sigma)^3|\zeta(\sigma+it)|^4|\zeta(\sigma+2it)|,
\]
which excludes any zero at $1+it$ as $\sigma\downarrow1$. Quantitatively,
for $1\le\sigma\le2$ and $|t|\ge1$, the identity
\[
  \zeta(s)=\frac{s}{s-1}-s\int_1^\infty \{v\}v^{-s-1}\dd v
\]
shows that $|\zeta(\sigma+it)|$ and $|\zeta'(\sigma+it)|$ are
$O(1+|t|)$. Setting $\delta=(1+|t|)^{-9}$, the trigonometric bound gives
$|\zeta(\sigma+it)|^{-1}=O((1+|t|)^7)$ for $\sigma\in[1+\delta,2]$.
Between $1+\delta$ and any $\sigma\in[1,1+\delta]$, the variation of
$\zeta$ is $O((1+|t|)^{-8})$, preserving the reciprocal bound at large
height. Compact heights follow by continuity (with $\zeta(s)^{-1}\to0$
at the simple pole $s=1$, where $\xi(1)=\tfrac12\ne0$). Splitting off
$\tfrac12$ from $\{v\}$ and integrating by parts once using the bounded
primitive $(\{v\}^2-\{v\})/2$ gives polynomial growth of $\zeta(q)$ down
to $\re q=0$.

Thus $\Theta(q)$ is holomorphic across every finite boundary point and
satisfies $|\Theta(i\eta)|=|\xi(i\eta)/\xi(1+i\eta)|=1$ by
$\xi(1-q)=\xi(q)$ and $\overline{\xi(q)}=\xi(\bar q)$. By the preceding
bounds, the Euler product on $\re(1+q)\ge2$ and $\re q\ge2$, and
Stirling's formula \cite[Eq.~5.11.1]{dlmf} for
$\Gamma(q/2)/\Gamma((1+q)/2)$, $\Theta(q)$ has at most polynomial growth
in $\re q\ge0$. Applying the maximum principle to
$\Theta(q)/(1+\eps q)^m$ on expanding right half-disks for a large fixed
$m$ and letting $\eps\downarrow0$ yields $|\Theta(q)|\le1$ on $\re q>0$;
hence $\Theta$ is inner. On the positive real ray $q=R\to+\infty$,
$\zeta(R)/\zeta(1+R)\to1$ and Stirling's formula give
\[
  \Theta(R)=\frac{R-1}{R+1}\sqrt\pi\,\frac{\Gamma(R/2)}{\Gamma((R+1)/2)}
  \frac{\zeta(R)}{\zeta(1+R)}\sim \sqrt{\frac{2\pi}{R}}.
\]
At $s=1$, $\zeta(2s-1)$ has residue $\tfrac12$, whence
\[
  \operatorname*{Res}_{s=1}\varphi(s)
  =\frac{\sqrt\pi\,\Gamma(\tfrac12)}{2\Gamma(1)\zeta(2)}
  =\frac{\pi}{2\zeta(2)}=\frac3\pi=\frac1{\vol(M)},
  \qquad
  \vol(M)=\int_{-1/2}^{1/2}\!\!\int_{\sqrt{1-x^2}}^\infty
  \frac{\dd y\,\dd x}{y^2}=\frac{\pi}{3}.
\]
The identities $\varphi(\tfrac12-ir)\varphi(\tfrac12+ir)=1$ and
$|\varphi(\tfrac12-ir)|=1$ follow directly from \eqref{eq:eisenstein},
\eqref{eq:theta-xi}, and $\xi(s)=\xi(1-s)$, and boundedness away from
$s=1$ follows from \eqref{eq:eisenstein} and $|\Theta|\le1$.
\end{proof}

\subsection{Absence of a singular inner factor at infinity}\label{subsec:no-singular}

\begin{proposition}[Blaschke-jet characterization of $\cM$]\label{prop:model-jets}
Under the Cayley transform $w=(q-1)/(q+1)$, $\Theta$ has no singular
inner factor on the unit disk $\D$. Consequently, $\Theta\Aa$ consists
precisely of all functions in $\Aa=H^2(\re q>0)$ vanishing to order at
least $m_\rho$ at every nontrivial zero $\rho$ of $\zeta(s)$.
\end{proposition}

\begin{proof}
The map $F(q)\mapsto g(w)=\sqrt{2}\,(1-w)^{-1}F((1+w)/(1-w))$ is a
unitary isomorphism from $\Aa$ onto the disk Hardy space $H^2(\D)$
intertwining bounded analytic multipliers. Composing $\Theta$ with the
inverse Cayley map yields an inner function $\widetilde\Theta$ on $\D$
with $\widetilde\Theta(0)=\Theta(1)=\xi(1)/\xi(2)\ne0$. Its zeros in
$\D$ satisfy the Blaschke condition by Jensen's formula and boundedness;
by \eqref{eq:theta-xi} and Lemma~\ref{lem:inner}, they are precisely the
images $w_\rho=(\rho-1)/(\rho+1)$ of the nontrivial zeros $\rho$ of
$\zeta(s)$ ($0<\re\rho<1$), with multiplicities $m_\rho$. Since $\Theta$
is holomorphic across every finite point of $\re q=0$, the only possible
accumulation point of $\{w_\rho\}$ on $\partial\D$ is $w=1$.

Form the normalized Blaschke product $\cB(w)$ over all $w_\rho$ with
multiplicities $m_\rho$, with each factor positive at $w=0$:
\[
  \frac{|w_\rho|}{w_\rho}\frac{w_\rho-w}{1-\overline{w_\rho}w}.
\]
On any compact arc of $\partial\D\setminus\{1\}$, the distance from $w$
to the tail zeros is bounded below, so each tail factor differs from $1$
by $O(1-|w_\rho|)$; hence $\cB$ extends analytically with modulus $1$
across every arc avoiding $1$. Multiplication by $\cB$ is an isometry of
$H^2(\D)$ whose range consists precisely of all functions vanishing to
order at least $m_\rho$ at each $w_\rho$ (for finite products by
unitarily moving each zero to $0$ and dividing out $w$, and for the
infinite product by dividing by finite prefixes and extracting a weak
limit in a bounded ball of $H^2(\D)$).

Finite division and the maximum principle show that
$\psi=\widetilde\Theta/\cB$ is zero-free with $|\psi|\le1$ on $\D$.
Because both $\widetilde\Theta$ and $\cB$ extend holomorphically with
modulus $1$ across $\partial\D\setminus\{1\}$, the positive harmonic
function $h=-\log|\psi|\ge0$ tends to $0$ uniformly on compact arcs of
$\partial\D\setminus\{1\}$. Taking a weak-$*$ limit of the measures
$h(re^{i\phi})\,\dd\phi/(2\pi)$ as $r\uparrow1$ (each of total mass
$h(0)$) therefore represents $h$ as the Poisson integral of a point mass
$c_0\delta_1$ ($c_0\ge0$), giving $h(w)=c_0(1+w)/(1-w)$ on $w\in(0,1)$.
In half-plane coordinates $q=R=(1+w)/(1-w)$, this reads
$|\Theta(R)|\le|\psi(w)|=e^{-c_0 R}$ as $R\to+\infty$. Comparing with
\eqref{eq:real-ray} forces $c_0=0$. Thus $\widetilde\Theta$ is a
unimodular constant multiple of $\cB$, proving the proposition.
\end{proof}

\section{Realization in the automorphic wave space}\label{sec:wave}

Having defined the half-plane model $(\cM, Z(u))$ in \sr{sec:halfplane},
we now transport it unitarily into two copies of $L^2(M,\dd A)$. Using
mean-zero incomplete Eisenstein wave packets and unfolding
(Lemma~\ref{lem:unfold}), we construct the wave subspace
$\K=\cW\cM\subset\cP\oplus\cP$ and wave generator $G$ satisfying
\eqref{eq:intro-start}. Finally, Lemma~\ref{lem:uetake} establishes the
unitary equivalence between $\tfrac12\Id-i\sT_0$ and Uetake's
pole-corrected Lax--Phillips generator $-2A_c$, completing Part~(1) of
Theorem~\ref{thm:path}.

\subsection{Incomplete Eisenstein packets and unfolding}
For $f\in C_c^\infty(0,\infty)$, define the incomplete Eisenstein
series, its Mellin transform, and its centered version by
\begin{equation}\label{eq:packets}
\begin{aligned}
  \cE f(\tau)&=\sum_{g\in\Gamma_\infty\backslash\Gamma}f(\im g\tau),\\
  F(s)&=\int_0^\infty f(y)y^{-s}\frac{\dd y}{y},\qquad F_0(r)=F(\tfrac12+ir),\\
  \cE_0 f&=\cE f-\frac{F(1)}{\vol(M)}.
\end{aligned}
\end{equation}
On any compact subset of $M$, the lower support cutoff of $f$ bounds
both entries of the bottom row of $g$, so the sum is finite; high in the
cusp, every non-identity term has height at most $1/y$, so $\cE f$ is
compactly supported on $M$. Unfolding against $1$ gives
$\int_M \cE f\,\dd A=F(1)$, so $\cE_0 f$ has mean zero. Let $\cP$ be the
closed span of $\{\cE_0 f:f\in C_c^\infty(0,\infty)\}$ in $L^2(M,\dd A)$.

Using inner products linear in the first argument, set
$\cL=L^2(\R,\dd r/(2\pi))$ and define on $\cL$ the operator
\[
  (\cR F_0)(r)=\varphi(\tfrac12-ir)F_0(-r),\qquad \Pi=\frac{\Id+\cR}{2}.
\]
By Lemma~\ref{lem:inner}, $|\varphi(\tfrac12-ir)|=1$ and
$\varphi(\tfrac12-ir)\varphi(\tfrac12+ir)=1$, so $\cR$ is a unitary
involution and $\Pi$ is an orthogonal projection.

\begin{lemma}[Unfolding isometry]\label{lem:unfold}
For all $f,g\in C_c^\infty(0,\infty)$,
\begin{equation}\label{eq:unfold}
  \langle\cE_0 f,\cE_0 g\rangle_{L^2(M)}
  =2\langle\Pi F_0,\Pi G_0\rangle_{\cL}.
\end{equation}
Consequently, the map $\cU\Pi F_0=2^{-1/2}\cE_0 f$ extends to a unitary
isomorphism $\cU:\Pi\cL\to\cP$.
\end{lemma}

\begin{proof}
Since $f,g\in C_c^\infty(0,\infty)$, their Mellin transforms $F(s)$ and
$G(s)$---as well as the analytic conjugates
$s\mapsto\overline{G(\bar s)}=\int_0^\infty \overline{g(y)}y^{-s}\dd y/y$
and $s\mapsto\overline{G(1-\bar s)}$---are entire with rapid vertical
decay on every vertical strip. Unfolding $\cE g$ against $\cE f$,
inserting Mellin inversion
$f(y)=\frac{1}{2\pi i}\int_{(\sigma)}F(s)y^s\dd s$ ($\sigma>1$),
interchanging sum and integral by Fubini's theorem, and integrating
$E(x+iy,s)$ over $x\in[0,1]$ using its constant term
$y^s+\varphi(s)y^{1-s}$ yields
\[
  \langle\cE f,\cE g\rangle_{L^2(M)}
  =\frac{1}{2\pi i}\int_{(\sigma)}F(s)\big(\overline{G(1-\bar s)}
    +\varphi(s)\overline{G(\bar s)}\big)\dd s.
\]
Shifting the contour to $\re s=\tfrac12$ via Lemma~\ref{lem:inner}
crosses only the simple pole of $\varphi(s)$ at $s=1$ with residue
$1/\vol(M)$, picking up $F(1)\overline{G(1)}/\vol(M)$---precisely the
mean-value term subtracted by centering. Substituting $s=\tfrac12+ir$
and changing $r\mapsto -r$ in the scattering term converts the integral
on $\re s=\tfrac12$ into
$\langle(\Id+\cR)F_0,G_0\rangle_{\cL}=2\langle\Pi F_0,\Pi G_0\rangle_{\cL}$.
Since $F_0(r)=\int_\R e^{-v/2}f(e^v)e^{-irv}\dd v$ ranges over a dense
subspace of $\cL$, $\cU$ extends to a unitary operator $\Pi\cL\to\cP$.
\end{proof}

\subsection{The wave generator in energy coordinates}
Let $\Delta=-y^2(\partial_x^2+\partial_y^2)$ be the nonnegative
Friedrichs Laplacian on $L^2(M,\dd A)$. Every smooth packet $\cE f$ lies
in $\Dom(\Delta)$, and the constant function $1$ lies in $\Dom(\Delta)$
with eigenvalue $0$: approximating $1$ by smooth cusp cutoffs $\chi_Y$
transitioning from $1$ to $0$ on $y\in[Y,2Y]$ with derivative $O(1/Y)$
gives $\chi_Y\to1$ in $L^2(M)$ and $\|\Delta^{1/2}\chi_Y\|^2=O(1/Y)\to0$,
so closedness of $\Delta^{1/2}$ forces $\Delta^{1/2}1=0$ and hence
$1\in\Dom(\Delta)$ with $\Delta 1=0$. By $\Gamma$-invariance of
$\Delta$,
\[
  \Delta\,\cE_0 f=\cE(-y^2 f'')=\cE_0(-y^2 f''),
\]
since integrating by parts gives Mellin transform $s(1-s)F(s)$, which
vanishes at $s=1$. Because $C_c^\infty(\R)$ is a core for
$-\partial_v^2+\tfrac14$ on $L^2(\R)$ and $\Pi$ commutes with
$M_{1/4+r^2}$, the packets $\Pi F_0$ form a graph core for $M_{1/4+r^2}$
on $\Pi\cL$. Hence $\Delta$ contains the self-adjoint operator
$\cU M_{1/4+r^2}\cU^*$ on $\cP$; agreement of resolvents at $\pm i$
shows that $\cP$ reduces $\Delta$. Set
\[
  D=(\Delta|_{\cP}-\tfrac14\Id)^{1/2}=\cU M_{|r|}\cU^*.
\]

Along the boundary $q=2s-1=2ir$, the relation $\eta=2r$ introduces a
factor of $2$ in the time scale. For $F\in L^2(i\R,\dd\eta/(2\pi))$,
set $a(r)=\sqrt2\,F(2ir)$ (a unitary change of variable into $\cL$) and
let $S_{\sgn}$ denote multiplication by $\sgn r$ on $\cL$. Define
\begin{equation}\label{eq:wave-unitary}
  \cW F=(\cU\Pi a,\,-i\cU\Pi S_{\sgn}a)\in\cP\oplus\cP.
\end{equation}
Since $\cR S_{\sgn}=-S_{\sgn}\cR$, $S_{\sgn}$ maps $(\Id-\Pi)\cL$
unitarily onto $\Pi\cL$, so $\cW:L^2(i\R,\dd\eta/(2\pi))\to\cP\oplus\cP$
is unitary. Because $\Pi r=|r|\Pi S_{\sgn}$ and $\Pi S_{\sgn} r=|r|\Pi$
on $\Dom(M_r)$, $\cW$ conjugates multiplication by $r$ to the
self-adjoint wave generator
\begin{equation}\label{eq:wave-gen}
  G=\begin{pmatrix}0&iD\\-iD&0\end{pmatrix}\qquad
  \text{on }\Dom(D)\oplus\Dom(D).
\end{equation}
For $F\in\Aa$, multiplying by $e^{-u(2ir)}=e^{-2iur}$ on the boundary
corresponds under $\cW$ to $e^{-2iuG}$. Setting
\begin{equation}\label{eq:K-T0}
  \K=\cW\cM\subset\cP\oplus\cP,\qquad
  \sT_0=\cW T^{\mathrm{in}}\cW^*\quad\text{on }\Dom(\sT_0)=\cW\Dom(T^{\mathrm{in}}),
\end{equation}
we immediately obtain \eqref{eq:intro-start}:
\begin{equation}\label{eq:compression-id}
  e^{-u/2}e^{iu\sT_0}=\cW Z(u)\cW^*=P_{\K}e^{-2iuG}|_{\K}\qquad(u\ge0).
\end{equation}
Thus $\K$ and $\sT_0$ are defined directly on two copies of
$L^2(M,\dd A)$ without assigning finite norm to any individual
Eisenstein series.

\subsection{Identification with Uetake's starting operator}
We verify that the generator $\tfrac12\Id-i\sT_0=\cW Q\cW^*$ is
unitarily equivalent to Uetake's pole-corrected Lax--Phillips generator
$-2A_c$ \cite[pp.~109--114]{uetake07}, completing the second clause of
Theorem~\ref{thm:path}(1).

\begin{lemma}[Unitary equivalence with Uetake's generator]\label{lem:uetake}
The operator $Q$ in \eqref{eq:initial-semigroup} (and hence
$\tfrac12\Id-i\sT_0=\cW Q\cW^*$ on $\K$) is unitarily equivalent to
Uetake's pole-corrected generator $-2A_c$ \cite[Theorem~4.4(ii)]{uetake07},
including their domains.
\end{lemma}

\begin{proof}
In Uetake's outgoing representation \cite[pp.~109--114]{uetake07} (with
Laplace variable $p=q/2=s-\tfrac12$ and time rescaling $t=2u$, so that
$e^{2uA_c}$ is the $2u$-right-shift compression), the outgoing map $T_+$
carries the compressed space unitarily onto
$K_c=L^2(\R_-)\ominus S_{c0}L^2(\R_-)$. Apply the scaled unitary
Fourier--Laplace transform
\[
  f\longmapsto \frac{1}{\sqrt2}\int_{-\infty}^0 e^{q\tau/2}f(\tau)\dd\tau
\]
from $L^2(-\infty,0)$ onto $\Aa=H^2(\re q>0)$ (with boundary measure
$\dd\eta/(2\pi)$). Since $S_{c0}$ has Fourier--Laplace symbol
\[
  S_{c0}(q/2)=\frac{\xi(q)}{\xi(-q)}=\frac{\xi(q)}{\xi(1+q)}=\Theta(q)
\]
(using the functional equation $\xi(-q)=\xi(1+q)$), the image of $K_c$
is precisely $\cM=\Aa\ominus\Theta\Aa$. Translation to the right by $2u$
in the outgoing coordinate multiplies boundary values by $e^{iu\eta}$,
so its compression yields $Z(u)^*$.

On the boundary space $L^2(i\R,\dd\eta/(2\pi))$, the $\C$-linear unitary
involution
\[
  (\mathcal{J}_0 F)(i\eta)=\Theta(i\eta)F(-i\eta)
\]
exchanges $\Aa$ and $\Theta\Aa^\perp$ because
$\Theta(i\eta)\Theta(-i\eta)=1$. It therefore preserves their
intersection $\cM=\Aa\cap\Theta\Aa^\perp$ and swaps the multipliers
$e^{iu\eta}$ and $e^{-iu\eta}$, conjugating $Z(u)^*$ to $Z(u)$. Taking
strong right derivatives of the compressed semigroups at $u=0$ proves
that $Q$ is unitarily equivalent to $-2A_c$, including their generator
domains.
\end{proof}

\section{Hardy strip quotients and exact dyadic cuts}\label{sec:strips}

We now move from the half-plane $\re q>0$ into horizontal strips inside
the critical strip $|\im z|<\tfrac12$ ($q=\tfrac12-iz$). The key
analytic challenge is that deterministic dyadic cuts might pass directly
through zeros of $\zeta$. After introducing the strip quotients
$K_\Theta(I)$ and conformal disk transport (Lemma~\ref{lem:strip-disk})
together with classical unit-interval zero counts and vertical lower
bounds (Lemma~\ref{lem:xi-bounds}), we prove in
Proposition~\ref{prop:exact-cuts} that edge zeros produce no singular
inner factor. This yields unconditional unitarity of the polar maps
$U_I,V_I,\pol(J_*)$ (Corollary~\ref{cor:polar-unitary}). Finally,
Lemma~\ref{lem:halfplane-hs} records the starting half-plane
Hilbert--Schmidt bound used for Stage~0 of the path in \sr{sec:path}.

\subsection{Hardy strips from the scattering multiplier}
Introduce the rotated strip coordinate $q=\tfrac12-iz$, so that the
right half-plane $\re q>0$ becomes $\im z>-\tfrac12$ and the critical
strip $0<\re q<1$ becomes $|\im z|<\tfrac12$. For any open interval
$I=(b-h,b+h)\subseteq(-\tfrac12,\tfrac12)$, let
$\mathcal S_I=\{z\in\C:\im z\in I\}$ and let $H^2(\im z\in I)$ denote
the Hilbert space of holomorphic functions $f$ on $\mathcal S_I$ whose
horizontal $L^2$ norms are uniformly bounded:
\[
  \sup_{y\in I}\int_{-\infty}^\infty |f(x+iy)|^2\,\frac{\dd x}{2\pi}<\infty.
\]
If $\widehat f_b(\omega)=\int_\R f(x+ib)e^{-ix\omega}\dd x$ denotes the
Fourier transform of $f$ along the midline $\im z=b$, then taking the
Fourier transform of the Cauchy--Riemann equations against compactly
supported frequency tests shows that the Fourier transform on the line
$\im z=b+y$ is $e^{-y\omega}\widehat f_b(\omega)$. By Fatou's lemma at
$y\to\pm h$ and dominated convergence, $f$ admits $L^2$ boundary values
on both edges $\im z=b\pm h$, and Plancherel's theorem gives the exact
Hilbert norm
\begin{equation}\label{eq:strip-plancherel}
  \norm{f}_{H^2(\im z\in I)}^2
  =\int_\R \Big(|f(x+i(b-h))|^2+|f(x+i(b+h))|^2\Big)\frac{\dd x}{2\pi}
  =\int_\R 2\cosh(2h\omega)\,|\widehat f_b(\omega)|^2\,\frac{\dd\omega}{(2\pi)^2}.
\end{equation}

Define the strip quotient Hilbert space
\begin{equation}\label{eq:strip-quotient}
  K_\Theta(I)=H^2(\im z\in I)\big/\overline{\Theta(\tfrac12-iz)H^2(\im z\in I)}.
\end{equation}
Since $e^{-uq}=e^{-u/2}e^{iuz}$ and $|e^{iu(x+i(b\pm h))}|=e^{-bu\mp hu}$,
multiplication by $e^{iuz}$ induces a strongly continuous \emph{group}
$e^{iuT(I)}$ ($u\in\R$) on $K_\Theta(I)$ satisfying
\begin{equation}\label{eq:strip-group-bound}
  \norm{e^{iuT(I)}}\le e^{-bu+h|u|}\qquad(u\in\R).
\end{equation}
For any open subinterval $I'\subset I$, the inequality
$e^{-2y\omega}\le 2\cosh(2h\omega)$ ($|y|\le h$) in
\eqref{eq:strip-plancherel} implies that the squared $L^2$ norm on each
horizontal line in $\mathcal S_{I'}$ is at most the sum of the two
squared edge norms of $\mathcal S_I$. Summing the two edges of $I'$
therefore shows that restriction induces a bounded intertwiner
$r_{I,I'}:K_\Theta(I)\to K_\Theta(I')$ of norm at most $\sqrt2$.
Similarly, on the full critical strip $I_*=(-\tfrac12,\tfrac12)$,
restriction from the half-plane $\re q>0$ defines a bounded operator
\begin{equation}\label{eq:Jstar}
  J_*:\cM\longrightarrow K_\Theta(I_*),\qquad
  F(q)\longmapsto [F(\tfrac12-iz)],
\end{equation}
of norm at most $\sqrt2$, descending from $\Aa/\Theta\Aa$ and
intertwining $Z(u)=e^{-u/2}e^{iuT^{\mathrm{in}}}$ with
$e^{-u/2}e^{iuT(I_*)}$ for $u\ge0$.

\begin{lemma}[Identification with the $\xi$-quotient and conformal map to the disk]\label{lem:strip-disk}
For every open interval $I=(b-h,b+h)\subseteq(-\tfrac12,\tfrac12)$:
\begin{enumerate}
\item The closed subspaces $\overline{\Theta(\tfrac12-iz)H^2(\im z\in I)}$
      and $\overline{\xi(\tfrac12-iz)H^2(\im z\in I)}$ coincide in
      $H^2(\im z\in I)$.
\item The conformal map $w=\tanh\big(\frac{\pi(z-ib)}{4h}\big)$ from
      $\mathcal S_I$ onto $\D$ induces a unitary isomorphism
      \[
        \Phi_I:H^2(\im z\in I)\longrightarrow H^2(\D),\qquad
        (\Phi_I f)(w)=f(z(w))\left(\frac{\dd z}{\dd w}\right)^{1/2},
      \]
      intertwining multiplication by any bounded analytic function
      $m(z)$ on $\mathcal S_I$ with multiplication by $m(z(w))$ on
      $H^2(\D)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), \eqref{eq:theta-xi} gives
$\xi(\tfrac12-iz)=\Theta(\tfrac12-iz)\xi(\tfrac32-iz)$. On the closed
strip $|\im z|\le\tfrac12$, we have $1\le\re(\tfrac32-iz)\le2$, so by
Lemma~\ref{lem:inner} and Stirling's formula, $\xi(\tfrac32-iz)$ is
zero-free and bounded while its reciprocal grows at most like
$c_1 e^{c_1|\re z|}$. For any $f\in H^2(\im z\in I)$ and $\eps>0$, the
function $f_\eps(z)=e^{-\eps z^2}f(z)/\xi(\tfrac32-iz)$ belongs to
$H^2(\im z\in I)$, and $\xi(\tfrac32-iz)f_\eps=e^{-\eps z^2}f\to f$ in
$H^2(\im z\in I)$ as $\eps\downarrow0$ by dominated convergence on the
two edges. Thus $\xi(\tfrac32-iz)$ has dense multiplier range, proving
equality of the closed ranges.

For (2), write $\tau=\frac{\pi(z-ib)}{4h}$. As $x$ runs over $\R$, the
top and bottom edges $z=x+i(b\pm h)$ satisfy
$\tau=\frac{\pi x}{4h}\pm i\frac{\pi}{4}$ and map bijectively onto the
upper and lower open semicircles $w=e^{\pm i\phi}\in\partial\D$
($\phi\in(0,\pi)$), respectively, with Jacobian
\[
  \left|\frac{\dd w}{\dd z}\right|
  =\frac{\pi}{4h|\cosh\tau|^2}
  =\frac{\pi}{2h\cosh(\frac{\pi x}{2h})}
  =\left|\frac{\dd\phi}{\dd x}\right|.
\]
The derivative $\dd z/\dd w=\frac{4h}{\pi}(1-w^2)^{-1}$ admits a
holomorphic square root on $\D$, chosen positive at $0$. Truncating the
midline Fourier transform $\widehat f_b$ in \eqref{eq:strip-plancherel}
to compact intervals yields a dense subspace of functions bounded on the
closed strip, and multiplying each such function by $e^{-\eps(z-ib)^2}$
preserves density as $\eps\downarrow0$ while absorbing the
$O(e^{\pi|x|/(4h)})$ growth of $(\dd z/\dd w)^{1/2}$. On this dense
class, $\Phi_I f$ is bounded analytic on $\D$ and, because the two edges
biject onto the two open semicircles of $\partial\D$,
\[
  \int_{\partial\D}|(\Phi_I f)(e^{i\phi})|^2\,\frac{\dd\phi}{2\pi}
  =\int_{\partial\mathcal S_I}|f(z)|^2\left|\frac{\dd z}{\dd w}\right|
    \left|\frac{\dd w}{\dd z}\right|\frac{\dd x}{2\pi}
  =\int_{\partial\mathcal S_I}|f(z)|^2\,\frac{\dd x}{2\pi}.
\]
The resulting isometry extends by density with the same pointwise
formula (since point evaluations are continuous on both sides). Its
closed range contains all polynomials $p(w)$, whose preimages
$\sqrt{w'(z)}\,p(w(z))$ decay exponentially as $|x|\to\infty$ uniformly
on $\mathcal S_I$; hence $\Phi_I$ is unitary. The scalar factor
$(\dd z/\dd w)^{1/2}$ commutes with multipliers, giving the intertwining
relation.
\end{proof}

\subsection{Classical zero count and strip lower bound}
Write $V(z)=\xi(\tfrac12-iz)$. Its distinct zeros are
$\lambda=x_\lambda+iy_\lambda=i(\rho-\tfrac12)$ with
$x_\lambda=-\im\rho$, $y_\lambda=\re\rho-\tfrac12\in(-\tfrac12,\tfrac12)$,
and orders $m_\lambda=m_\rho$. Note that $V(iy)=\xi(\tfrac12+y)>0$ for
all $y\in\R$: by $\xi(s)=\xi(1-s)$ it suffices to check real
$\sigma\ge\tfrac12$, where $\zeta(\sigma)>0$ for $\sigma>1$,
$\xi(1)=\tfrac12>0$, and on $\sigma\in(0,1)$ the alternating series
$(1-2^{1-\sigma})\zeta(\sigma)=\sum_{n\ge1}(-1)^{n-1}n^{-\sigma}>0$
forces $\zeta(\sigma)<0$ while $\sigma(\sigma-1)<0$.

\begin{lemma}[Unit-interval count and vertical lower bound]\label{lem:xi-bounds}
Let $V(z)=\xi(\tfrac12-iz)$ and let $\{\lambda=x_\lambda+iy_\lambda\}$
be its distinct zeros with orders $m_\lambda$. There is an absolute
constant $K_1>0$ such that for every $x\in\R$,
\begin{equation}\label{eq:unit-count-lower}
  \sum_{|x_\lambda-x|\le1}m_\lambda\le K_1\log(3+|x|),
  \qquad\text{and}\qquad
  \exists\,t\in[x,x+1]:\ |V(t+iy)|\ge e^{-K_1(1+|x|)}\quad(|y|\le1).
\end{equation}
\end{lemma}

\begin{proof}
Set $s_0=2-ix$. On the disk $|s-s_0|\le 3$, use $\xi(s)=\xi(1-s)$ when
$\re s<0$. Stirling's formula, the polynomial bound of
Lemma~\ref{lem:inner} on the remaining strip, and compactness at low
heights give $\log|\xi(s)|\le c_1\log(3+|x|)-\tfrac{\pi}{4}|x|+c_1$,
whereas at the center $s_0$ we have $|\zeta(2-ix)|\ge\zeta(2)^{-1}>0$
and Stirling's formula gives
$\log|\xi(2-ix)|\ge -\tfrac{\pi}{4}|x|-c_2\log(3+|x|)$. Every zero
$\rho$ with $|\im\rho+x|\le1$ lies in the inner disk
$|s-s_0|\le\sqrt{5}<3$, so Jensen's formula on $|s-s_0|\le3$ yields the
unit-interval count
$\sum_{|x_\lambda-x|\le1}m_\lambda\le K_1'\log(3+|x|)$
(cf.\ \cite[Ch.~15]{davenport}).

For the lower bound, apply the Hadamard product of $\xi(s)$
\cite[Ch.~12, 15]{davenport}: for any $t\in[x,x+1]$ avoiding every
$x_\lambda$ and any $\sigma=\tfrac12+y\in[-\tfrac12,\tfrac32]$,
integrating $\re(\xi'/\xi)(v-it)$ from $v=2$ to $v=\sigma$ gives
\[
  \log|V(t+iy)|=\log|\xi(2-it)|
  +\sum_{|x_\lambda-t|\le 2}m_\lambda\log\left|\frac{\sigma-it-\rho}{2-it-\rho}\right|
  +O(\log(3+|x|)).
\]
Here the far zeros $|x_\lambda-t|>2$ contribute $O(\log(3+|x|))$
uniformly for $\sigma\in[-\tfrac12,\tfrac32]$, because each term
$\re(v-it-\rho)^{-1}$ is $O(|x_\lambda-t|^{-2})$ (summed in unit bands
via the count above), while the Hadamard constant terms satisfy
$\re(1/\rho)=\beta/(\beta^2+\gamma^2)\le(\beta^2+\gamma^2)^{-1}$
(with $|\gamma|$ bounded away from $0$ since $V(iy)>0$) and are
therefore absolutely summable.

Let $N_x$ be the number of zeros (counted with multiplicity) having
$x_\lambda\in[x-2,x+3]$, a set containing every nearby term for each
$t\in[x,x+1]$. Covering $[x-2,x+3]$ by the unit-radius intervals about
$x-1,x+1,x+2$ gives $N_x\le 3K_1'\log(5+|x|)$. Deleting open intervals of
radius $(2N_x+2)^{-1}$ around each such $x_\lambda$ leaves at least one
$t\in[x,x+1]$ at distance $\ge(2N_x+2)^{-1}$ from every $x_\lambda$.
Then $|\sigma-it-\rho|\ge|t-x_\lambda|\ge(2N_x+2)^{-1}$ and
$|2-it-\rho|\le\sqrt{8}<3$ whenever $|x_\lambda-t|\le2$, so the nearby
sum satisfies
\[
  \sum_{|x_\lambda-t|\le2}m_\lambda
    \log\left|\frac{\sigma-it-\rho}{2-it-\rho}\right|
  \ge -N_x\log\big(6(N_x+1)\big)
  \ge -c_3\log(3+|x|)\log\log(6+|x|).
\]
Combining this with
$\log|\xi(2-it)|\ge -\tfrac{\pi}{4}(|x|+1)-c_2\log(3+|x|)$ yields
$|V(t+iy)|\ge e^{-K_1(1+|x|)}$ for all $|y|\le1$.
\end{proof}

\subsection{Exact edge zeros, kernel retention, and polar unitarity}
We now show that zeros lying directly on a dyadic boundary $\partial I$
create no singular inner factor in $K_\Theta(I)$, so deterministic
dyadic subdivision works without ever testing whether a cut hits a zero.

\begin{proposition}[Exact jet description and totality]\label{prop:exact-cuts}
For every open interval $I=(b-h,b+h)\subseteq(-\tfrac12,\tfrac12)$:
\begin{enumerate}
\item The closed subspace
      $E(I)=\overline{\Theta(\tfrac12-iz)H^2(\im z\in I)}$ consists
      precisely of all functions in $H^2(\im z\in I)$ whose jets of
      orders $0,\ldots,m_\lambda-1$ vanish at every zero
      $\lambda=x_\lambda+iy_\lambda$ of $V(z)=\xi(\tfrac12-iz)$
      satisfying the \emph{strict} condition $y_\lambda\in I$.
\item The primal vectors
      \begin{equation}\label{eq:primal}
        \frac{V(z)}{(z-\lambda)^j}\qquad(y_\lambda\in I,\ 1\le j\le m_\lambda)
      \end{equation}
      belong to $H^2(\im z\in I)$ and have dense span in $K_\Theta(I)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\step{Step 1 (Blaschke factorization on the disk)}
By Lemma~\ref{lem:strip-disk}, transport $E(I)$ to $H^2(\D)$ via
$\Phi_I$. By Lemma~\ref{lem:inner} and Stirling's formula, $V$ is
bounded on $|\im z|\le\tfrac12$; set $v(w)=V(z(w))/M_I$ so that
$|v(w)|\le1$ on $\D$. Because $V(ib)=\xi(\tfrac12+b)>0$, we have
$w_\lambda\ne0$ for every interior node $y_\lambda\in I$. Moreover,
$1-|w_\lambda|\le c_I e^{-\pi|x_\lambda|/(2h)}$ for large $|x_\lambda|$,
so \eqref{eq:unit-count-lower} implies the Blaschke condition for the
interior nodes $y_\lambda\in I$. Form their normalized Blaschke product
$B(w)$ (with each factor positive at $0$). As in
Proposition~\ref{prop:model-jets}, the only possible boundary
accumulation points are $\pm1$, so $B$ extends analytically with modulus
$1$ across every compact arc of $\partial\D\setminus\{\pm1\}$,
multiplication by $B$ is an isometry of $H^2(\D)$ onto the subspace
vanishing on all interior jets ($y_\lambda\in I$), and $\psi=v/B$ is
zero-free on $\D$ with $|\psi|\le1$.

\step{Step 2 (Absence of singular measure across boundary zeros and at $\pm1$)}
Let $U=-\log|\psi|\ge0$, a positive harmonic function on $\D$. Taking a
weak-$*$ limit of $U(re^{i\phi})\,\dd\phi/(2\pi)$ as $r\uparrow1$
represents $U$ as the Poisson integral of a finite positive Borel
measure $\mu$ on $\partial\D$. Away from $\pm1$, both $v$ and $B$ extend
holomorphically across $\partial\D\setminus\{\pm1\}$, and hence so does
$\psi=v/B$. If $\psi$ has a zero of finite order $m$ at
$e^{i\phi_0}\ne\pm1$ (corresponding to a zeta zero lying directly on
$\partial I$), factoring out $(w-e^{i\phi_0})^m$ leaves a nonvanishing
analytic factor; for $r\ge\tfrac12$, $|\log|re^{i\phi}-e^{i\phi_0}||$ is
dominated locally by $c_4+|\log|\phi-\phi_0||\in L^1$, so by dominated
convergence $\mu$ has absolutely continuous density $-\log|\psi|$ on
$\partial\D\setminus\{\pm1\}$.

A point mass $c_0>0$ of $\mu$ at $w=1$ would force
$U(w)\ge c_0(1+w)/(1-w)$ on $w\in(0,1)$. In strip coordinates $z=t+ib$,
$w=\tanh(\frac{\pi t}{4h})$, this reads $U(w)\ge c_0 e^{\pi t/(2h)}$ as
$t\to+\infty$. However, $|\psi|\ge|v|$ gives
$U(w)\le -\log|V(t+ib)|+\log M_I$, which along the sequence
$t\in[x,x+1]$ in Lemma~\ref{lem:xi-bounds} is bounded above by
$K_1(1+|x|)+\log M_I$, contradicting exponential growth
$c_0 e^{\pi t/(2h)}$. The negative ray $t\to-\infty$ similarly excludes
any atom at $w=-1$.

\step{Step 3 (Outer density and proof of (1))}
Hence $\dd\mu=g\,\dd m$ is absolutely continuous with respect to
normalized arc measure $\dd m$ on $\partial\D$, with
$g\in L^1(\partial\D)$, $g\ge0$. Defining the Herglotz integral
\[
  L_g(w)=\int_{\partial\D}\frac{\omega+w}{\omega-w}\,g(\omega)\,\dd m(\omega),
\]
we have $\psi=\eta e^{-L_g}$ for a unimodular constant $\eta$. The
bounded multipliers $u_j=\bar\eta\exp L_{\min(g,j)}$ satisfy
$|\psi u_j|\le1$ and
\[
  (\psi u_j)(0)=\exp\!\left(-\int_{\partial\D}\big(g-\min(g,j)\big)\dd m\right)\longrightarrow 1
  \qquad(j\to\infty),
\]
whence $\|\psi u_j-1\|_{H^2(\D)}^2\le 2-2\re(\psi u_j)(0)\to0$.
Multiplying by polynomials shows $\overline{\psi H^2(\D)}=H^2(\D)$, so
$\overline{v H^2(\D)}=B H^2(\D)$, proving (1).

\step{Step 4 (Totality of primal vectors and proof of (2))}
The vectors \eqref{eq:primal} belong to $H^2(\im z\in I)$ by
removability on compact sets and boundedness of $V$ on the closed strip,
which yields uniform $O(1/|x|)$ decay. Their jets vanish at every node
$\mu\ne\lambda$ and span the $m_\lambda$-dimensional jet space at
$\lambda$. Enumerating the distinct interior nodes, the tail Blaschke
product $B_{\mathrm{tail}}$ omitting the first $p$ nodes has modulus $1$
almost everywhere on $\partial\D$ and satisfies $B_{\mathrm{tail}}(0)\to1$
as $p\to\infty$, so $\|B_{\mathrm{tail}}-1\|_2^2=2-2\re B_{\mathrm{tail}}(0)\to0$.
Hence $B_{\mathrm{tail}}F\to F$ in $H^2(\D)$ first for polynomials and
then by density for all $F\in H^2(\D)$. Because $B_{\mathrm{tail}}F$
vanishes to full order at every tail node, its class modulo $BH^2(\D)$
has jet support only among the first $p$ nodes; matching those finitely
many jets with the transforms of \eqref{eq:primal} gives the same class
by (1).
\end{proof}

Now bisect any open interval $I=(b-h,b+h)\subseteq(-\tfrac12,\tfrac12)$
into its open halves $I_-=(b-h,b)$ and $I_+=(b,b+h)$, and let
$I^\circ=(b-h/2,b+h/2)$ be the concentric interval of half the length
(Figure~\ref{fig:dyadic}). Define the restriction pair and its kernel by
\begin{equation}\label{eq:kernel-def}
  S_I=(r_{I,I_-},r_{I,I_+}):K_\Theta(I)\longrightarrow
    K_\Theta(I_-)\oplus K_\Theta(I_+),\qquad
  J(I)=\ker S_I.
\end{equation}
By intertwining, $J(I)$ is invariant under $e^{iuT(I)}$ for all
$u\in\R$, and transitivity of restriction maps $J(I)$ into $J(I^\circ)$.
Let $\pol(F)$ denote the partial isometry in the polar decomposition
$F=\pol(F)|F|$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth, font=\small]
  \begin{scope}[xshift=0cm]
    \node[anchor=west,font=\bfseries\small] at (-0.2,3.25) {(a) One dyadic cut in the $z$-plane};
    \fill[figfill!65] (0,0.4) rectangle (5.8,2.6);
    \fill[figamber!14] (0,0.95) rectangle (5.8,2.05);
    \draw[thick,figblue] (0,0.4) -- (5.8,0.4);
    \draw[thick,figblue] (0,2.6) -- (5.8,2.6);
    \draw[densely dotted,figamber] (0,0.95) -- (5.8,0.95);
    \draw[densely dotted,figamber] (0,2.05) -- (5.8,2.05);
    \draw[thick,dashed,figamber] (0,1.5) -- (5.8,1.5);
    \node[anchor=east,font=\footnotesize,figblue] at (-0.05,2.6) {$b+h$};
    \node[anchor=east,font=\footnotesize,figamber] at (-0.05,1.5) {$b$};
    \node[anchor=east,font=\footnotesize,figblue] at (-0.05,0.4) {$b-h$};
    \node[anchor=west,font=\footnotesize,figblue] at (5.88,2.32) {$I_+$};
    \node[anchor=west,font=\footnotesize,figamber] at (5.88,1.5) {$I^\circ$};
    \node[anchor=west,font=\footnotesize,figblue] at (5.88,0.68) {$I_-$};
    \fill[figblue] (1.25,2.32) circle (2.2pt) node[right=3pt,font=\scriptsize] {$\lambda\in\mathcal S_{I_+}$};
    \fill[figblue] (4.35,0.68) circle (2.2pt) node[left=3pt,font=\scriptsize] {$\lambda'\in\mathcal S_{I_-}$};
    \fill[figamber] (2.9,1.5) circle (2.6pt) node[above=3pt,font=\scriptsize,figamber] {cut zero (mode in $J(I)$)};
    \node[anchor=west,font=\footnotesize] at (0,-0.18) {$U_I=\pol(S_I|_{J(I)^\perp}): J(I)^\perp\xrightarrow{\sim} K_\Theta(I_-)\oplus K_\Theta(I_+)$};
    \node[anchor=west,font=\footnotesize] at (0,-0.65) {$V_I=\pol(r_{I,I^\circ}|_{J(I)}): J(I)\xrightarrow{\sim} J(I^\circ)$};
  \end{scope}

  \begin{scope}[xshift=7.4cm]
    \node[anchor=west,font=\bfseries\small] at (-0.1,3.25) {(b) Continuous path $\sT_\theta$ on $\K$};
    \draw[thick,->,figblue] (0.2,1.50) -- (6.3,1.50) node[right,font=\footnotesize] {$\theta$};
    \foreach \x/\lbl in {0.4/0, 2.0/{\frac12}, 3.6/{\frac34}, 4.8/{\frac78}, 6.0/1} {
      \draw[thick,figblue] (\x,1.38) -- (\x,1.62);
      \node[below=4pt,font=\footnotesize] at (\x,1.38) {$\lbl$};
    }
    \fill[figblue] (0.4,1.50) circle (2.3pt);
    \fill[figblue] (2.0,1.50) circle (2.3pt);
    \fill[figblue] (3.6,1.50) circle (2.3pt);
    \fill[figamber] (6.0,1.50) circle (2.6pt);
    \node[above=6pt,font=\footnotesize,align=center] at (0.4,1.62) {$\sT_0$\\[-1pt]{\scriptsize ($\cM$)}};
    \node[above=6pt,font=\footnotesize,align=center] at (2.0,1.62) {$\sT_{\theta_0}$\\[-1pt]{\scriptsize ($K_\Theta(I_*)$)}};
    \node[above=6pt,font=\footnotesize,align=center] at (3.6,1.62) {$\sT_{\theta_1}$\\[-1pt]{\scriptsize ($h_1=\frac14$)}};
    \node[above=6pt,font=\footnotesize,align=center,figamber] at (6.0,1.62) {$N=H+iC$\\[-1pt]{\scriptsize ($h_n\to0$)}};
    \draw[->,figgray] (0.55,0.48) -- (1.85,0.48) node[midway,below=2pt,font=\scriptsize,align=center] {Stage 0\\[-1pt]$\pol(J_*)$};
    \draw[->,figamber] (2.15,0.48) -- (3.45,0.48) node[midway,below=2pt,font=\scriptsize,align=center] {decouple\\[-1pt]$+\,U_I\oplus V_I$};
    \node[font=\footnotesize,figgray] at (4.85,0.48) {$\cdots$};
    \node[anchor=west,font=\scriptsize,figgray] at (0.15,-0.58) {Half-plane semigroup on $[0,\tfrac12)$; $C_0$-group on $[\tfrac12,1]$};
  \end{scope}
\end{tikzpicture}
\caption{Geometric mechanism of the polar-transport deformation: (a) bisecting a horizontal strip $\mathcal S_I$ isolates center-line zeros inside $J(I)=\ker S_I$ and halves every component width via $U_I$ and $V_I$; (b) the resulting path $\sT_\theta$ connects Uetake's compression $\sT_0$ to the normal endpoint $N=H+iC$ on the fixed wave space $\K$.}
\label{fig:dyadic}
\end{figure}

\begin{corollary}[Unconditional unitarity of the polar maps]\label{cor:polar-unitary}
For every open interval $I=(b-h,b+h)\subseteq(-\tfrac12,\tfrac12)$, the
subspace $J(I)$ consists precisely of all classes in $K_\Theta(I)$ whose
jets off the center line $\im z=b$ vanish, and is spanned densely by
\eqref{eq:primal} with $y_\lambda=b$. Moreover, the maps
\begin{equation}\label{eq:polar-maps}
\begin{aligned}
  U_I&=\pol\big(S_I|_{J(I)^\perp}\big):
    J(I)^\perp\longrightarrow K_\Theta(I_-)\oplus K_\Theta(I_+),\\
  V_I&=\pol\big(r_{I,I^\circ}|_{J(I)}\big):
    J(I)\longrightarrow J(I^\circ)
\end{aligned}
\end{equation}
are unitary (including the degenerate cases $J(I)=\{0\}$ and
$J(I)^\perp=\{0\}$), and the initial restriction
$J_*:\cM\to K_\Theta(I_*)$ in \eqref{eq:Jstar} is injective with dense
range, so $\pol(J_*):\cM\to K_\Theta(I_*)$ is unitary.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:exact-cuts}(1), an element of $K_\Theta(I)$
lies in $\ker S_I$ if and only if its jets vanish on $I_-\cup I_+$,
leaving only the center-line jets $y_\lambda=b$. In disk coordinates,
multiplying by the Blaschke product of all noncentral nodes maps the
center-line Hardy quotient isometrically onto $J(I)$ while commuting
with multipliers, so the tail-Blaschke argument of
Proposition~\ref{prop:exact-cuts}(2) gives density of \eqref{eq:primal}
with $y_\lambda=b$ in $J(I)$ (trivially when no center-line nodes exist).
Because each parent primal vector in $I_-$ or $I_+$ restricts to zero in
the opposite child quotient, the image of $S_I$ contains the primal
vectors \eqref{eq:primal} of both $I_-$ and $I_+$ separately; hence
$S_I|_{J(I)^\perp}$ is injective with dense range and $U_I$ is unitary.
Similarly, $r_{I,I^\circ}|_{J(I)}$ is injective by the jet description
and has dense range in $J(I^\circ)$ by the center-line primal vectors,
so $V_I$ is unitary.

Finally, for $J_*:\cM\to K_\Theta(I_*)$, vanishing in $K_\Theta(I_*)$
kills all jets in $0<\re q<1$ by Proposition~\ref{prop:exact-cuts}(1)
and thus forces $0$ in $\cM$ by Proposition~\ref{prop:model-jets}. On
the other hand, the half-plane primal functions
\begin{equation}\label{eq:halfplane-primal}
  \frac{\Theta(q)}{(q-\rho)^j}\qquad(1\le j\le m_\rho)
\end{equation}
belong to $\Aa$ by removability and decay. Dividing their boundary
values by $\Theta$ gives $(q-\rho)^{-j}$, which lies in the opposite
half-plane Hardy space $\Aa^\perp$; hence \eqref{eq:halfplane-primal}
belongs to $\cM=\Aa\ominus\Theta\Aa$. The same tail-Blaschke argument,
transported by the Cayley map, gives their totality in $\cM$, and their
images under $J_*$ span arbitrary jets at each single node, proving
density of $\operatorname{ran}(J_*)$ and unitarity of $\pol(J_*)$.
\end{proof}

\subsection{Resolvent bound and Jordan structure at the half-plane end}
We close this section by recording the Hilbert--Schmidt resolvent bound
and primary decomposition of the starting half-plane generator $Q$ in
\eqref{eq:initial-semigroup}, which supply the $\theta=0$ input for
Stage~0 of the path in \sr{sec:path}.

\begin{lemma}[Half-plane resolvent bound and primary spaces]\label{lem:halfplane-hs}
For every $t\ge1$, $R=(Q+t\,\Id)^{-1}$ on $\cM$ is Hilbert--Schmidt with
\begin{equation}\label{eq:halfplane-hs}
  t\norm{R}_2^2\le \sum_\rho m_\rho\re\frac{1}{\rho+t}\le c_5\log(2+t),
\end{equation}
where the sum ranges over distinct nontrivial zeros $\rho$ and $c_5>0$
is an absolute constant. The generalized eigenspace of $Q$ at each
$\rho$ is spanned by \eqref{eq:halfplane-primal} and forms a single
Jordan block of size $m_\rho$, with no other spectrum.
\end{lemma}

\begin{proof}
Since the multiplier $(q-t)/(q+t)$ has modulus at most $1$ on $\re q>0$,
the operator $\Id-2tR$ is a contraction on $\cM$. For each nontrivial
zero $\rho$ and $0\le k<m_\rho$, let $k_{\rho,k}\in\cM$ denote the
reproducing-kernel derivative satisfying
$\langle f, k_{\rho,k}\rangle = f^{(k)}(\rho)$ for all $f\in\cM$. For
any finite set $\mathcal F$ of zeros, the finite-dimensional span
$V_{\mathcal F}=\operatorname{span}\{k_{\rho,k} : \rho\in\mathcal F,\ 0\le k<m_\rho\}$
is invariant under $R^*$ because by Leibniz's rule,
\[
  \langle f, R^* k_{\rho,k}\rangle
  =\left.\frac{\dd^k}{\dd q^k}\right|_{q=\rho}\frac{f(q)}{q+t}
  =\sum_{j=0}^k \binom{k}{j}\frac{(-1)^{k-j}(k-j)!}{(\rho+t)^{k-j+1}} f^{(j)}(\rho),
\]
showing that $R^*|_{V_{\mathcal F}}$ is triangular in jet order with
diagonal entries $\overline{(\rho+t)^{-1}}$ repeated $m_\rho$ times. On
the compression $R_{\mathcal F}=P_{V_{\mathcal F}}R|_{V_{\mathcal F}}$,
contractivity of $\Id-2tR_{\mathcal F}$ gives
$\re R_{\mathcal F}\ge t R_{\mathcal F}^* R_{\mathcal F}$. Taking the
trace in a triangular basis yields
\[
  t\norm{R_{\mathcal F}}_2^2
  \le \tr(\re R_{\mathcal F})
  =\sum_{\rho\in\mathcal F}m_\rho\re\frac{1}{\rho+t}.
\]
By Proposition~\ref{prop:model-jets}, the subspaces $V_{\mathcal F}$
exhaust $\cM$, so letting $\mathcal F$ increase and summing over
$|\im\rho|\le t$ and dyadic bands via \eqref{eq:unit-count-lower} proves
\eqref{eq:halfplane-hs}.

Compact resolvent implies purely discrete spectrum. For the vectors
$e_j(q)=\Theta(q)/(q-\rho)^j$ in \eqref{eq:halfplane-primal} at a fixed
$\rho$ (with $e_0=0$), the quotient multiplier $R$ of $(q+t)^{-1}$
satisfies $(\rho+t)Re_j+Re_{j-1}=e_j$, because the discrepancy for $j=1$
is $\Theta(q)/(q+t)\in\Theta\Aa$. Thus $e_j\in\Dom Q$ and
$(Q-\rho\,\Id)e_j=e_{j-1}$, yielding a full Jordan block of size
$m_\rho$. Conversely, if $(R-(\mu+t)^{-1}\Id)^k v=0$ for some $\mu\in\C$
and $k\ge1$, then for every zero $\rho'\ne\mu$ the operator
$(R^*-\overline{(\mu+t)^{-1}}\Id)^k$ is invertible on the
$R^*$-invariant space $V_{\{\rho'\}}$, forcing $v\perp V_{\{\rho'\}}$.
Totality of jets then implies
$\operatorname{codim}\bigl(\overline{\operatorname{span}_{\rho'\ne\rho}V_{\{\rho'\}}}\bigr)\le\dim V_{\{\rho\}}=m_\rho$,
excluding any extraneous eigenvalue or larger primary space.
\end{proof}

\section{Uniform resolvent bounds and Hilbert--Schmidt polar transport}\label{sec:transport}

This section provides the quantitative engine behind the convergence
rate \eqref{eq:intro-rate}. Lemma~\ref{lem:strip-uniform} establishes
uniform imaginary-part and Hilbert--Schmidt resolvent bounds across
arbitrary finite partitions of the critical strip.
Lemma~\ref{lem:sylvester} then solves the positive Sylvester equation
$PX+XP=EP+PF$ directly on $\mathfrak S_2$ with no lower bound on $P$,
and Lemma~\ref{lem:polar-step} applies it to bound the Hilbert--Schmidt
cost of one polar-transport step uniformly in the number of dyadic
components.

\subsection{Uniform generator and Hilbert--Schmidt estimates on strips}
\begin{lemma}[Bounded imaginary part and uniform resolvent bounds]\label{lem:strip-uniform}
Let $I=(b-h,b+h)\subseteq(-\tfrac12,\tfrac12)$ be an open interval, and
let $\cH_I$ be one of the three component spaces $K_\Theta(I)$, the
center-line kernel $J(I)$, or the quotient $K_\Theta(I)/J(I)\cong J(I)^\perp$
(with its compressed group $e^{iuT}$ and resolvent $R_T(z)=(T-z\,\Id)^{-1}$).
Then $T$ decomposes as
\begin{equation}\label{eq:im-bound}
  T=A+iY,\qquad A=A^*,\qquad Y=Y^*,\qquad \norm{Y-b\,\Id}\le h,
\end{equation}
with $\Dom(T)=\Dom(A)=\Dom(T^*)$.

Furthermore, if $T=\bigoplus_{k=1}^L T_k$ is the direct sum of any
finite collection of such component generators partitioning all
nontrivial zeros $\lambda=x_\lambda+iy_\lambda$ once (with each interval
$I_k=(b_k-h_k,b_k+h_k)\subseteq(-\tfrac12,\tfrac12)$), then for all
$t\ge4$ and both signs,
\begin{equation}\label{eq:uniform-hs}
  \norm{R_T(\pm it)}\le (t-\tfrac12)^{-1},\qquad
  \norm{R_T(\pm it)}_2^2\le K_2\frac{\log(2+t)}{t},
\end{equation}
with an absolute constant $K_2>0$ independent of the partition. The same
estimates (with an enlarged absolute constant in the Hilbert--Schmidt
bound) hold for $A=\re T$, and on each component $T_k$ at the reflected
spectral parameters $z_k'=\mp it+2ib_k$ (with
$\|R_{T_k}(z_k')\|\le(t-\tfrac12)^{-1}$). Every such $T$ has compact
resolvent and one Jordan block of size $m_\lambda$ at each node
$\lambda$ carried by that component.
\end{lemma}

\begin{proof}
Differentiating $\|e^{iuT}v\|^2\le e^{-2bu+2h|u|}\|v\|^2$ from
\eqref{eq:strip-group-bound} at $u=0$ from both sides gives
\[
  |\im\langle Tv,v\rangle-b\|v\|^2|\le h\|v\|^2\qquad(v\in\Dom(T)),
\]
since $\left.\frac{\dd}{\dd u}\right|_{u=0}\|e^{iuT}v\|^2=-2\im\langle Tv,v\rangle$.
By polarization, there is a unique bounded self-adjoint operator $Y$
representing the imaginary-part quadratic form with
$\|Y-b\,\Id\|\le h$, and $A=T-iY$ is symmetric on $\Dom(T)$. Integrating
\eqref{eq:strip-group-bound} against $e^{\mp tu}$ for $t>\tfrac12$ shows
that $\pm it$ lie in the resolvent set of $T$ with
$\|R_T(\pm it)\|\le(t-\tfrac12)^{-1}$. By a Neumann series at large $t$,
$A\pm it\,\Id$ are surjective, so $A$ is self-adjoint and $T^*=A-iY$ on
$\Dom(A)$.

For the Hilbert--Schmidt bound, fix a finite set $\mathcal F$ of nodes
carried by a component $\cH_I$ and form the finite-dimensional jet span
$V_{\mathcal F}\subset\cH_I$ generated by the reproducing-kernel
derivatives $k_{\lambda,j}$ ($\lambda\in\mathcal F$, $0\le j<m_\lambda$):
on $K_\Theta(I)$ these are the strip jet representers directly; on
$J(I)^\perp$ the off-center representers already lie in $J(I)^\perp$
because $J(I)=\ker S_I$ kills off-center jets; and on $J(I)$ we take the
orthogonal projections $P_{J(I)}k_{\lambda,j}$ of center-line
representers. In all three cases, $e^{-iuT^*}V_{\mathcal F}=V_{\mathcal F}$,
so $V_{\mathcal F}\subset\Dom(T^*)=\Dom(T)$ is $T^*$-invariant.
Consequently, the compression $T_{\mathcal F}$ is triangular in jet
order with diagonal entries $\lambda$ repeated $m_\lambda$ times, obeys
\eqref{eq:im-bound}, and has resolvent $R_{\mathcal F}$ equal to the
compression of $R_T$. For $R_{\mathcal F}=R_{T_{\mathcal F}}(it)$
($t\ge4$),
\[
  (t-\tfrac12)R_{\mathcal F}^*R_{\mathcal F}
  \le \im R_{\mathcal F}
  =R_{\mathcal F}^*(t\,\Id-\im T_{\mathcal F})R_{\mathcal F}.
\]
Taking the trace in a triangular basis and summing over all components
of the partition gives
\[
  (t-\tfrac12)\norm{R_{\mathcal F}}_2^2
  \le \sum_{\lambda\in\mathcal F}m_\lambda\frac{t-y_\lambda}{x_\lambda^2+(t-y_\lambda)^2}
  \le c_6 t\sum_\lambda\frac{m_\lambda}{t^2+x_\lambda^2}
  \le K_2'\log(2+t),
\]
using \eqref{eq:unit-count-lower} over $|x_\lambda|\le t$ and dyadic
shells. Dividing by $t-\tfrac12$ gives the claimed order for the squared
norm; at $-it$ use $-\im R_{\mathcal F}$ instead. Because the finite jet
projections increase strongly to the identity, Fatou's lemma on squared
matrix entries proves \eqref{eq:uniform-hs}.

The corresponding bounds for $A$ follow from
$R_A-R_T=iR_A Y R_T$. At the reflected spectral parameter
$z_k'=\mp it+2ib_k$, since $I_k\subseteq(-\tfrac12,\tfrac12)$ implies
$|b_k|+h_k\le\tfrac12$, we have
$|\im z_k'-b_k|-h_k=|\mp t+b_k|-h_k\ge t-(|b_k|+h_k)\ge t-\tfrac12$,
yielding $\|R_{T_k}(z_k')\|\le(t-\tfrac12)^{-1}$, and the resolvent
identity from $\mp it$ (a shift of size $|2b_k|\le1$) transfers the
Hilbert--Schmidt bound. Finally, the primal vectors \eqref{eq:primal}
supply a Jordan block of size $m_\lambda$ at each carried node, and the
same jet-orthogonality argument as in Lemma~\ref{lem:halfplane-hs}
excludes any other spectrum or larger primary space.
\end{proof}

\subsection{A positive Sylvester equation without lower bounds}
The key analytic tool enabling polar transport without ever bounding
$P^{-1}$ is the following Hilbert--Schmidt estimate for the positive
Sylvester equation.

\begin{lemma}[Positive Sylvester bound in $\mathfrak S_2$]\label{lem:sylvester}
Let $P$ be a bounded, positive, injective operator on a Hilbert space
(not assumed boundedly invertible). If $X,E,F\in\mathfrak S_2$ satisfy
\begin{equation}\label{eq:sylv}
  PX+XP=EP+PF,
\end{equation}
then
\begin{equation}\label{eq:sylv-bound}
  \norm{X}_2\le\norm{E}_2+\norm{F}_2.
\end{equation}
\end{lemma}

\begin{proof}
On the Hilbert space $\mathfrak S_2$ of Hilbert--Schmidt operators, left
multiplication $L_P(A)=PA$ and right multiplication $R_P(A)=AP$ are
commuting positive self-adjoint operators with joint spectral variables
$v,w>0$ (neither coordinate axis carries spectral projection because $P$
is injective). In their joint spectral representation, \eqref{eq:sylv}
reads $(v+w)X=wE+vF$, so
\[
  X=\frac{w}{v+w}\,E+\frac{v}{v+w}\,F.
\]
Since $0\le\frac{w}{v+w}\le1$ and $0\le\frac{v}{v+w}\le1$ almost
everywhere with respect to the joint spectral measure, the triangle
inequality immediately yields $\|X\|_2\le\|E\|_2+\|F\|_2$.
\end{proof}

\subsection{One-step polar transport cost}
When a bounded injective dense-range intertwiner maps one strip action
to another, identifying codomain with domain via its polar unitary turns
the intertwiner into a bounded positive injective operator $P$. The next
lemma bounds the resulting Hilbert--Schmidt resolvent difference
uniformly in the number of components.

\begin{lemma}[Polar comparison between intertwined actions]\label{lem:polar-step}
Let $\cH=\bigoplus_{k=1}^L\cH_k$ be a finite orthogonal direct sum, let
$h\in(0,\tfrac12]$ and $b_k\in\R$ satisfy $|b_k|+h\le\tfrac12$, and let
$T=\bigoplus_{k=1}^L T_k$ and $T'=\bigoplus_{k=1}^L T_k'$ generate
strongly continuous groups on $\cH$ whose components admit the bounded
imaginary-part decomposition \eqref{eq:im-bound} (with
$\Dom(T_k)=\Dom(T_k^*)$, $\Dom(T_k')=\Dom(T_k'^*)$) satisfying
\[
  \norm{\im T_k-b_k\,\Id}\le h,\qquad \norm{\im T_k'-b_k\,\Id}\le h
  \qquad(1\le k\le L).
\]
Suppose $P=\bigoplus_{k=1}^L P_k$ is a bounded, positive, injective
operator on $\cH$ satisfying $P_k e^{iuT_k}=e^{iuT_k'}P_k$ for all
$u\in\R$. Fix $z=\pm it$ ($t\ge4$) and $z_k'=\bar z+2ib_k$, and assume
that $R=R_T(z)$ and $R'=R_{T'}(z)$ satisfy the global Hilbert--Schmidt
bound \eqref{eq:uniform-hs}, while $R_{T_k}(z_k')$ and $R_{T_k'}(z_k')$
have operator norm at most $(t-\tfrac12)^{-1}$. Set
$E_k=R_{T_k}(z)-R_{T_k}(z_k')^*$ and $F_k=R_{T_k'}(z)-R_{T_k'}(z_k')^*$.
Then on every component $k$,
\begin{equation}\label{eq:rs-sylv}
  P_k(R_{T_k}(z)-R_{T_k'}(z))+(R_{T_k}(z)-R_{T_k'}(z))P_k=E_k P_k-P_k F_k,
\end{equation}
and the direct-sum resolvent difference satisfies
\begin{equation}\label{eq:step-hs}
  \norm{R-R'}_2\le K_3 h\,t^{-3/2}\sqrt{\log(2+t)}
\end{equation}
with an absolute constant $K_3>0$ independent of $L$ and $P$.
\end{lemma}

\begin{proof}
On each component $k$, intertwining at $z$ gives
$P_k R_{T_k}(z)=R_{T_k'}(z)P_k$, and intertwining at $z_k'$ gives
$R_{T_k}(z_k')^*P_k=P_k R_{T_k'}(z_k')^*$ on taking adjoints.
Subtracting yields \eqref{eq:rs-sylv}:
\begin{align*}
  P_k\big(R_{T_k}(z)-R_{T_k'}(z)\big)
  +\big(R_{T_k}(z)-R_{T_k'}(z)\big)P_k
  &=\big(R_{T_k}(z)-R_{T_k}(z_k')^*\big)P_k \\
  &\quad -P_k\big(R_{T_k'}(z)-R_{T_k'}(z_k')^*\big)
  =E_k P_k-P_k F_k.
\end{align*}
Since $R_{T_k}(z_k')^*=(T_k^*-\overline{z_k'}\,\Id)^{-1}=(T_k^*-z\,\Id+2ib_k\,\Id)^{-1}$
and $T_k-(T_k^*+2ib_k\,\Id)=2i(\im T_k-b_k\,\Id)$ has norm at most $2h$,
the resolvent identity gives
$E_k=-R_{T_k}(z_k')^*\big(2i(\im T_k-b_k\,\Id)\big)R_{T_k}(z)$, whence
\[
  \norm{E_k}_2
  =\norm{-R_{T_k}(z_k')^*\big(2i(\im T_k-b_k\,\Id)\big)R_{T_k}(z)}_2
  \le \frac{2h}{t-\tfrac12}\norm{R_{T_k}(z)}_2,
\]
and identically $\|F_k\|_2\le\frac{2h}{t-\tfrac12}\|R_{T_k'}(z)\|_2$.
Applying Lemma~\ref{lem:sylvester} to \eqref{eq:rs-sylv} on each
component and then summing squares via Minkowski's inequality on
$\ell^2(\{1,\dots,L\})$ gives
\[
  \norm{R-R'}_2
  =\left(\sum_{k=1}^L\norm{R_{T_k}(z)-R_{T_k'}(z)}_2^2\right)^{\!1/2}
  \le \frac{2h}{t-\tfrac12}\big(\norm{R}_2+\norm{R'}_2\big).
\]
Inserting the global Hilbert--Schmidt bound \eqref{eq:uniform-hs} and
using $t-\tfrac12\ge\tfrac78 t$ for $t\ge4$ yields \eqref{eq:step-hs}.
\end{proof}

\section{Continuous path interpolation and the normal endpoint}\label{sec:path}

We now assemble the continuous deformation $\sT_\theta$ ($0\le\theta\le1$)
on the fixed wave space $\K$. First, Lemma~\ref{lem:interp} connects any
two actions intertwined by a positive injective operator $P$ via complex
three-lines interpolation without inverting $P$. Subsection~\ref{subsec:path-def}
constructs $\sT_\theta$ inductively across dyadic subdivisions. Finally,
Propositions~\ref{prop:convergence} and~\ref{prop:spectrum} prove
convergence to the normal limit $N=H+iC$ and establish the exact joint
spectrum, completing Theorem~\ref{thm:path}.

\subsection{Interpolation without bounded inverses}
\begin{lemma}[Polar semigroup interpolation]\label{lem:interp}
Let $V_0(u)=e^{-uQ_0}$ and $V_1(u)=e^{-uQ_1}$ ($u\ge0$) be strongly
continuous contraction semigroups on a Hilbert space $\cH$, and let $P$
be a bounded, positive, injective operator on $\cH$ satisfying
$PV_0(u)=V_1(u)P$. Then for every $s\in[0,1]$ there is a unique
strongly continuous contraction semigroup $V_s(u)=e^{-uQ_s}$ on $\cH$
satisfying
\begin{equation}\label{eq:interp-def}
  V_s(u)P^s f=P^s V_0(u)f,\qquad
  P^{1-s}V_s(u)=V_1(u)P^{1-s}\qquad(u\ge0).
\end{equation}
Moreover:
\begin{enumerate}
\item The map $(s,u)\mapsto V_s(u)$ is jointly strongly continuous on
      $[0,1]\times[0,\infty)$.
\item If $R_0=(Q_0+t\,\Id)^{-1}$ and $R_1=(Q_1+t\,\Id)^{-1}$ ($t>0$) are
      Hilbert--Schmidt, then $R_s=(Q_s+t\,\Id)^{-1}$ is Hilbert--Schmidt,
      varies continuously in Hilbert--Schmidt norm on $s\in[0,1]$, and
      satisfies
      \begin{equation}\label{eq:log-convex}
        \norm{R_s}_2\le \norm{R_0}_2^{1-s}\norm{R_1}_2^s.
      \end{equation}
\item Under the Hilbert--Schmidt assumptions of (2), if $R_0$ and $R_1$
      have the same nonzero eigenvalues with identical algebraic
      multiplicities and Jordan block sizes, then $R_s$ has these same
      data for all $s\in[0,1]$.
\end{enumerate}
The same statements hold for strongly continuous groups $V_0(u),V_1(u)$
($u\in\R$) obeying a common scalar bound $\|V_j(u)\|\le e^{c_1 u+c_2|u|}$,
with resolvents $(Q_s+z\,\Id)^{-1}$ at all spectral parameters in the
half-planes $\re z>c_1+c_2$ and $\re z<c_1-c_2$.
\end{lemma}

\begin{proof}
\step{Step 1 (Existence and joint strong continuity)}
For $\eps>0$, let $E_\eps=\one_{[\eps,\|P\|]}(P)$. For any vectors
$g,h\in\cH$ with $g=E_\eps g$, the function
\[
  \psi(\alpha)=\langle P^\alpha V_0(u)P^{-\alpha}g,\,h\rangle
  \qquad(0\le\re\alpha\le1)
\]
is bounded and continuous on the closed strip $0\le\re\alpha\le1$ and
holomorphic in its interior. On $\re\alpha=0$, $P^{iy}$ is unitary so
$|\psi(iy)|\le\|g\|\|h\|$; on $\re\alpha=1$,
$P^{1+iy}V_0(u)P^{-1-iy}=P^{iy}V_1(u)P^{-iy}$ is also contractive, so
$|\psi(1+iy)|\le\|g\|\|h\|$. By the Phragm\'en--Lindel\"of three-lines
theorem, $|\psi(s)|\le\|g\|\|h\|$ for $s\in[0,1]$. Letting
$\eps\downarrow0$ defines a unique contraction $V_s(u)$ on the dense
range of $P^s$ via \eqref{eq:interp-def}, extending uniquely to $\cH$ and
satisfying the semigroup law and both intertwining identities in
\eqref{eq:interp-def}. As $(s,u)\to(s_0,u_0)$ and $f\in\cH$, injectivity
of $P$ ($\ker P=\{0\}$) ensures $P^s f\to P^{s_0}f$ by dominated
convergence in the spectral measure of $P$ (including at $s_0=0$, where
$P^0=\Id$), and hence
\begin{align*}
  \norm{V_s(u)P^{s_0}f-V_{s_0}(u_0)P^{s_0}f}
  &\le \norm{V_s(u)(P^{s_0}f-P^s f)}+\norm{P^s V_0(u)f-P^{s_0}V_0(u_0)f}\\
  &\le \norm{P^{s_0}f-P^s f}+\norm{P^s(V_0(u)f-V_0(u_0)f)} \\
  &\quad +\norm{(P^s-P^{s_0})V_0(u_0)f}\longrightarrow0.
\end{align*}
Because $P^{s_0}\cH$ is dense and $\|V_s(u)\|\le1$ uniformly,
$(s,u)\mapsto V_s(u)$ is jointly strongly continuous on
$[0,1]\times[0,\infty)$.

\step{Step 2 (Hilbert--Schmidt log-convexity and continuity)}
Integrating \eqref{eq:interp-def} gives $R_s P^s=P^s R_0$ and
$P^{1-s}R_s=R_1 P^{1-s}$. On $\mathfrak S_2$, let $v,w>0$ be the joint
spectral variables of left and right multiplication by $P$, with joint
spectral measure $E_{L_P,R_P}$. The intertwining $PR_0=R_1 P$ means
$v R_0=w R_1$ in the joint spectral calculus; restricting to
$\{w\ge\delta\}$ and letting $\delta\downarrow0$ shows
$\int(v/w)^2\dd\|E_{L_P,R_P}R_0\|_2^2=\|R_1\|_2^2<\infty$, so
$R_0\in\Dom((v/w)^s)$ for every $s\in[0,1]$ and
$\widetilde R_s=(v/w)^s R_0$ lies in $\mathfrak S_2$. H\"older's
inequality in the joint spectral measure yields
$\|\widetilde R_s\|_2\le\|R_0\|_2^{1-s}\|R_1\|_2^s$, and dominated
convergence against the finite spectral measure
$\dd\|E_{L_P,R_P}R_0\|_2^2+\dd\|E_{L_P,R_P}R_1\|_2^2$ gives
Hilbert--Schmidt continuity in $s\in[0,1]$. Since
$\widetilde R_s P^s=P^s R_0$ and $P^s$ has dense range,
$\widetilde R_s=R_s$, proving (2).

\step{Step 3 (Invariance of Jordan blocks and extension to groups)}
Since $P^s$ and $P^{1-s}$ are injective and intertwine $R_0,R_s,R_1$,
every nonzero $\mu\in\C$ and every integer $k\ge1$ satisfy
\[
  \dim\ker(R_0-\mu\,\Id)^k
  \le \dim\ker(R_s-\mu\,\Id)^k
  \le \dim\ker(R_1-\mu\,\Id)^k.
\]
By (2) all three operators are compact, so these dimensions are finite;
equality at the endpoints forces equality for every $s\in[0,1]$. Taking
successive differences counts the Jordan blocks of each size, proving
(3). For groups obeying $\|V_j(u)\|\le e^{c_1 u+c_2|u|}$, fix $u\in\R$
and apply the three-lines estimate to $e^{-c_1 u-c_2|u|}\psi(\alpha)$ to
retain the same bound on $V_s(u)$; the group law for signed $u$ follows
from the first intertwining identity on the dense range of $P^s$, and
integrating in both time directions yields (2) and (3) on the half-planes
$\re z>c_1+c_2$ and $\re z<c_1-c_2$.
\end{proof}

\subsection{Construction of the path \texorpdfstring{$\sT_\theta$}{T\_theta}}\label{subsec:path-def}
We assemble the continuous path $\sT_\theta$ on $\K$ ($0\le\theta\le1$),
always transporting back to $\K$ via the fixed unitary $\cW$ of
\eqref{eq:wave-unitary} on the outside.

\step{Stage 0: Half-plane to the full strip ($0\le\theta\le\tfrac12$)}
By Corollary~\ref{cor:polar-unitary}, $J_*:\cM\to K_\Theta(I_*)$ is
injective with dense range, so identifying $K_\Theta(I_*)$ with $\cM$
via $\pol(J_*)$ yields a bounded positive injective operator $P_*=|J_*|$
intertwining the damped contraction semigroups $Z(u)=e^{-uQ}$ and
$e^{-u/2}e^{iuT(I_*)}$. Applying Lemma~\ref{lem:interp} with $s=2\theta$
gives a contraction semigroup $e^{-uQ_{2\theta}}$ on $\cM$; set
\[
  \sT_\theta=\cW\,i(Q_{2\theta}-\tfrac12\Id)\,\cW^*
  \qquad(0\le\theta\le\tfrac12).
\]
Then $(\sT_\theta+it\,\Id)^{-1}=-i\cW(Q_{2\theta}+(t-\tfrac12)\Id)^{-1}\cW^*$
for $t>\tfrac12$. By Lemmas~\ref{lem:halfplane-hs},
\ref{lem:strip-uniform}, and~\ref{lem:interp}, $(\sT_\theta+4i\,\Id)^{-1}$
varies continuously in Hilbert--Schmidt norm on $[0,\tfrac12]$ and
preserves every algebraic multiplicity and Jordan block size.

\step{Dyadic stage $n\ge0$: Subdivision on $[\theta_n,\theta_{n+1}]$}
Set $\theta_n=1-2^{-n-1}$ and $h_n=2^{-n-1}$ ($n\ge0$). At depth $n=0$
($\theta_0=\tfrac12$), we start with the single full strip component
$K_\Theta(I_*)$ ($h_0=\tfrac12$), identified with $\K$ by
$W_0=\cW\pol(J_*)^*$. Inductively, at depth $n$ we have a finite
orthogonal direct sum of components of half-width $h_n$, each either a
full strip $K_\Theta(I)$ or an already-separated center-line kernel
$J(I)$, identified with $\K$ by a composite unitary $W_n$; after
completing the two half-steps below, $W_{n+1}$ is formed by composing
$W_n$ on the right with the block-diagonal adjoints of $U_I\oplus V_I$
(on full parents) and $V_I$ (on already-separated kernels).
Transporting the componentwise groups back to $\K$ gives
$e^{iu\sT_{\theta_n}}$, and transporting multiplication by each
component's center $b$ defines a bounded self-adjoint center operator
$C_n$ on $\K$ (with $\|C_n\|\le\tfrac12$).

On $[\theta_n,\theta_{n+1}]$, advance at constant speed through two
consecutive half-intervals:
\begin{enumerate}
\item \emph{First half (block decoupling).} On each full parent
      component $K_\Theta(I)$, split orthogonally as
      $J(I)^\perp\oplus J(I)$. Because $J(I)$ is invariant, the group
      $e^{iuT(I)}$ is block lower triangular in this decomposition.
      Multiply its strictly lower-left block by a scalar $\alpha$
      decreasing linearly from $1$ to $0$. Because
      \[
        \begin{pmatrix}M_{11}&0\\\alpha M_{21}&M_{22}\end{pmatrix}
        =\frac{1+\alpha}{2}\begin{pmatrix}M_{11}&0\\M_{21}&M_{22}\end{pmatrix}
        +\frac{1-\alpha}{2}
          \begin{pmatrix}\Id&0\\0&-\Id\end{pmatrix}
          \begin{pmatrix}M_{11}&0\\M_{21}&M_{22}\end{pmatrix}
          \begin{pmatrix}\Id&0\\0&-\Id\end{pmatrix},
      \]
      this defines a strongly continuous group retaining the exact parent
      norm bound \eqref{eq:strip-group-bound} by convexity. Its resolvent
      undergoes the identical linear scaling of the lower-left block and
      therefore varies continuously in Hilbert--Schmidt norm. For
      $\alpha>0$, the action is similar to $\alpha=1$ via
      $\operatorname{diag}(\Id,\alpha\,\Id)$, preserving all Jordan
      blocks; at $\alpha=0$, the diagonal blocks carry disjoint zero sets
      (off the cut vs.\ on the cut), so Proposition~\ref{prop:exact-cuts}
      and Lemma~\ref{lem:strip-uniform} preserve every algebraic order
      and Jordan block (including when $J(I)=\{0\}$ or $J(I)^\perp=\{0\}$).
      Already-separated kernels remain unchanged during this half-step.
\item \emph{Second half (polar transport to children).} On each parent,
      apply Lemma~\ref{lem:interp} to the decoupled diagonal groups and
      their prescribed children via the polar unitaries $U_I$ and $V_I$
      of \eqref{eq:polar-maps}: $J(I)^\perp$ (carrying the quotient
      group of $K_\Theta(I)/J(I)$) transports to
      $K_\Theta(I_-)\oplus K_\Theta(I_+)$, while $J(I)$ (whether newly
      split or already separate) transports to $J(I^\circ)$ without ever
      splitting an already-separated kernel a second time. By
      Corollary~\ref{cor:polar-unitary}, Lemma~\ref{lem:strip-uniform},
      and Lemma~\ref{lem:interp}, the interpolated resolvents vary
      continuously in Hilbert--Schmidt norm and preserve every algebraic
      multiplicity and Jordan block.
\end{enumerate}

Because every child interval lies inside its parent
$I=(b-h_n,b+h_n)\subseteq(-\tfrac12,\tfrac12)$, the undamped group on
every transported parent summand $\cH_I\subset\K$ at depth $n$ satisfies
\begin{equation}\label{eq:parent-group-bound}
  \norm{e^{iu\sT_\theta}|_{\cH_I}}\le e^{-bu+h_n|u|}
  \qquad(\theta\in[\theta_n,\theta_{n+1}],\ u\in\R).
\end{equation}
Since $|b|+h_n\le\tfrac12$, we have $\|e^{iu\sT_\theta}\|\le e^{|u|/2}$
for all $\theta\in[\tfrac12,1)$ and $u\in\R$, and the damped action
$e^{-u/2}e^{iu\sT_\theta}$ ($u\ge0$) is contractive on $[0,1)$.
Moreover, child centers differ from parent centers by at most $h_n/2$,
yielding
\begin{equation}\label{eq:center-cauchy}
  \norm{C_{n+1}-C_n}\le\frac{h_n}{2},\qquad
  C=\lim_{n\to\infty}C_n\ \text{in operator norm},\qquad
  \norm{C-C_n}\le h_n.
\end{equation}
For $m\ge n$, each level-$n$ summand reduces every later action and
$C_n$ is scalar on that summand, so $C_n$ commutes with $C_m$ and with
every resolvent of $A_m=\re\sT_{\theta_m}$.

\subsection{Convergence, normality, and proof of Theorem~\ref{thm:path}}
We separate the convergence to the normal endpoint $N=H+iC$ from the
spectral identification.

\begin{proposition}[Convergence to the normal endpoint $N=H+iC$]\label{prop:convergence}
Write $T_n=\sT_{\theta_n}$ and $A_n=\re T_n$. Then:
\begin{enumerate}
\item There is a self-adjoint operator $H=H^*$ on $\K$, strongly
      commuting with the bounded self-adjoint operator $C=\lim_n C_n$ of
      \eqref{eq:center-cauchy}, such that $N=H+iC$ on $\Dom N=\Dom H$ is
      normal with compact Hilbert--Schmidt resolvent.
\item There is an absolute constant $C_*>0$ such that for all $n\ge0$,
      all $t\ge4$, both signs, and all $\theta\in[\theta_n,\theta_{n+1}]$,
      the Hilbert--Schmidt rate \eqref{eq:intro-rate} holds.
\item As $\theta\uparrow1$, $e^{iu\sT_\theta}\to e^{iuN}$ strongly,
      locally uniformly in $u\in\R$.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix $n\ge0$ and $z=\pm it$ ($t\ge4$).

\step{Step 1 (Cost of the first half: block decoupling)}
On each full parent $K_\Theta(I)=J(I)^\perp\oplus J(I)$, the resolvent
$R_{T(I)}(z)$ is block lower triangular while the adjoint
$R_{T(I)}(\bar z+2ib)^*$ is block upper triangular:
\[
  R_{T(I)}(z)=\begin{pmatrix}R_{11}&0\\R_{21}&R_{22}\end{pmatrix},\qquad
  R_{T(I)}(\bar z+2ib)^*=\begin{pmatrix}*&*\\0&*\end{pmatrix}.
\]
Consequently, the discarded lower-left block $R_{21}$ of $R_{T(I)}(z)$
equals the lower-left block of $R_{T(I)}(z)-R_{T(I)}(\bar z+2ib)^*$.
Extracting the lower-left blocks is multiplication on left and right by
orthogonal projections, which cannot increase Hilbert--Schmidt norm. By
the resolvent bound for $E_k$ in the proof of Lemma~\ref{lem:polar-step}
and the global bound \eqref{eq:uniform-hs}, the direct sum of these
discarded blocks has Hilbert--Schmidt norm at most
$K_3' h_n t^{-3/2}\sqrt{\log(2+t)}$. Since the first half scales $R_{21}$
linearly by $\alpha\in[0,1]$, this bound holds throughout the first half,
and at the decoupled midpoint $\alpha=0$ the resolvent retains only the
diagonal blocks and thus has Hilbert--Schmidt norm no larger than that
of $R_{T_n}(z)$.

\step{Step 2 (Cost of the second half and Cauchy convergence of resolvents)}
During the second half, let $P$ be the direct sum of the positive
intertwiners from the decoupled midpoint to the level-$(n+1)$ children,
so $P^s$ intertwines the decoupled midpoint with the interpolated action
at $s\in[0,1]$. Differentiating \eqref{eq:parent-group-bound} as in
Lemma~\ref{lem:strip-uniform} confirms that on every parent component
$I=(b-h_n,b+h_n)$ the interpolated generator satisfies
$\|\im\sT_\theta-b\,\Id\|\le h_n$. Its global Hilbert--Schmidt norm at
$z=\pm it$ is bounded by \eqref{eq:uniform-hs} via log-convexity
\eqref{eq:log-convex} applied to the whole direct sum. At the reflected
parent shifts $z_k'=\bar z+2ib_k$, integrating \eqref{eq:parent-group-bound}
gives operator norm at most $(t-\tfrac12)^{-1}$ (since
$|b_k|+h_n\le\tfrac12$).
Lemma~\ref{lem:polar-step} applied to $P^s$ therefore compares the
interpolated resolvent with the decoupled midpoint. Combining Steps~1
and~2 yields, for all $\theta\in[\theta_n,\theta_{n+1}]$ and $t\ge4$,
\begin{equation}\label{eq:theta-step-hs}
  \norm{(\sT_\theta\pm it\,\Id)^{-1}-(T_n\pm it\,\Id)^{-1}}_2
  \le K_4 h_n\,t^{-3/2}\sqrt{\log(2+t)}.
\end{equation}
Summing the geometric series in $h_n=2^{-n-1}$ gives Cauchy convergence
of $R_{\sT_\theta}(z)=(\sT_\theta-z\,\Id)^{-1}$ in $\mathfrak S_2$
as $\theta\uparrow1$. For $z=\pm it$ the compact limit $R_\infty(z)$ satisfies
\begin{equation}\label{eq:rinfty-rate}
  \norm{R_{\sT_\theta}(z)-R_\infty(z)}_2
  \le C_* h_n\,t^{-3/2}\sqrt{\log(2+t)}.
\end{equation}

\step{Step 3 (Common-center comparison for the real parts $A_n$)}
In a direct comparison of $R_{T_n}(z)$ with $R_{A_n}(z)$, the bound
$\|\im T_n\|=O(1)$ alone gives no summable error. We compare both
$T_n$ and $T_{n+1}$ against their \emph{common} level-$n$ center $C_n$:
by \eqref{eq:im-bound} and \eqref{eq:center-cauchy},
$\|\im T_j-C_n\|\le h_n$ for both $j=n$ and $j=n+1$. Since $A_j+iC_n$ is
normal with $\|C_n\|\le\tfrac12$, we have
$\|R_{A_j+iC_n}(\pm it)\|\le(t-\tfrac12)^{-1}$, and the resolvent
identity gives
\[
  \norm{R_{T_j}(z)-R_{A_j+iC_n}(z)}_2
  \le \frac{h_n}{t-\tfrac12}\norm{R_{T_j}(z)}_2
  \le c_7 h_n\,t^{-3/2}\sqrt{\log(2+t)}
  \qquad(j=n,n+1).
\]
Combined with \eqref{eq:theta-step-hs}, this bounds
$\|R_{A_n+iC_n}(z)-R_{A_{n+1}+iC_n}(z)\|_2$ by
$c_8 h_n t^{-3/2}\sqrt{\log(2+t)}$. Both $A_n$ and $A_{n+1}$ reduce over
the level-$n$ parents; on each parent $C_n=b\,\Id$, so setting $w=z-ib$
and applying the shift identity
\[
  R_{A_n}(z)-R_{A_{n+1}}(z)
  =\big(\Id+(z-w)R_{A_n}(z)\big)\big(R_{A_n}(w)-R_{A_{n+1}}(w)\big)
   \big(\Id+(z-w)R_{A_{n+1}}(z)\big)
\]
keeps both outer factors uniformly bounded (by $1+|b|/t\le\tfrac98$).
Summing over $n$ shows that $R_{A_n}(\pm it)$ converges in
Hilbert--Schmidt norm at rate
\begin{equation}\label{eq:an-rate}
  \norm{R_{A_n}(\pm it)-R(\pm it)}_2
  \le C_*' h_n\,t^{-3/2}\sqrt{\log(2+t)}
\end{equation}
to Hilbert--Schmidt limits $R(\pm it)$ satisfying the resolvent identity
and $R(-it)=R(it)^*$.

\step{Step 4 (Exclusion of a limiting kernel, self-adjointness, and normality)}
At $n=0$, bounding operator norm by Hilbert--Schmidt norm in
\eqref{eq:an-rate} gives
\[
  \norm{(-it)R(it)-(-it)R_{A_0}(it)}
  \le t\norm{R(it)-R_{A_0}(it)}_2
  \le C_*'\,t^{-1/2}\sqrt{\log(2+t)}\longrightarrow0
  \qquad(t\to\infty).
\]
Since $(-it)R_{A_0}(it)\to\Id$ strongly by the spectral theorem for
$A_0$, we obtain $(-it)R(it)\to\Id$ strongly as $t\to\infty$. By the
limiting resolvent identity, all $R(\pm it)$ share a common kernel,
which must therefore be $\{0\}$. The adjoint identity $R(-it)=R(it)^*$
gives dense range, and the resolvent identity yields a common range on
which $R(z)^{-1}-R(w)^{-1}=(w-z)\Id$. Hence $H=z\,\Id+R(z)^{-1}$ is
independent of $z=\pm it$; taking adjoints gives $H^*=H$, with
$R_H(\pm it)=R(\pm it)$ Hilbert--Schmidt.

Because $C_n$ commutes with $R_{A_n}(z)$ for every $n$, passing to the
norm limit via \eqref{eq:center-cauchy} shows that $C$ commutes with
$R_H(\pm it)$. Hence $H$ and $C$ strongly commute and $N=H+iC$ on
$\Dom N=\Dom H$ is normal. For $Y_n=\im T_n$,
$R_{T_n}(z)=R_{A_n}(z)(\Id+iY_n R_{A_n}(z))^{-1}$.
Self-adjointness of $A_n$ gives $\|R_{A_n}(z)\|\le 1/t$.
By \eqref{eq:parent-group-bound}, $\|Y_n\|\le 1/2$, since
$|b|+h_n\le 1/2$ on each parent. Hence $\|Y_n R_{A_n}(z)\|\le1/(2t)\le1/8$.
Since $\|Y_n-C\|\le2h_n$ and $R_{A_n}(z)\to R_H(z)$ by \eqref{eq:an-rate},
the Neumann series gives norm convergence to
$R_H(z)(\Id+iC R_H(z))^{-1}=R_N(z)$.
Thus \eqref{eq:rinfty-rate} gives $R_\infty(z)=R_N(z)$, proving (1) and (2).

\step{Step 5 (Strong convergence of groups via Duhamel's formula)}
By \eqref{eq:parent-group-bound} and \eqref{eq:center-cauchy},
$\im\sT_\theta\to C$ in operator norm as $\theta\uparrow1$ (with
$\|\im\sT_\theta-C_n\|\le h_n$ on $[\theta_n,\theta_{n+1}]$). By \eqref{eq:rinfty-rate} at $z=4i$,
$R_{\re\sT_\theta}(4i)=(\Id-iR_{\sT_\theta}(4i)\im\sT_\theta)^{-1}R_{\sT_\theta}(4i)
\to R_H(4i)$ in norm, since the group bound gives
$\|R_{\sT_\theta}(4i)\im\sT_\theta\|\le(2/7)(1/2)=1/7$. Thus
$\re\sT_\theta\to H$ in norm resolvent sense. By continuous functional
calculus with compact spectral cutoffs,
$e^{iu\re\sT_\theta}\to e^{iuH}$ strongly, locally uniformly in $u\in\R$.
On $[\theta_n,\theta_{n+1}]$, because $C_n$ commutes with
$\re\sT_\theta$, Duhamel's perturbation identity for
$v\in\Dom(\re\sT_\theta)$ gives
\[
  e^{-uC_n}e^{iu\re\sT_\theta}v-e^{iu\sT_\theta}v
  =\int_0^u e^{i(u-\tau)\sT_\theta}(\im\sT_\theta-C_n)
    e^{-\tau C_n}e^{i\tau\re\sT_\theta}v\,\dd\tau.
\]
Using the global bound $\|e^{i(u-\tau)\sT_\theta}\|\le e^{|u-\tau|/2}$
from \eqref{eq:parent-group-bound}, $\|e^{-\tau C_n}e^{i\tau\re\sT_\theta}\|\le e^{|\tau|/2}$,
and $\|\im\sT_\theta-C_n\|\le h_n$, the integral has norm at most
$h_n|u|e^{|u|/2}\|v\|$. By density and \eqref{eq:center-cauchy},
$e^{iu\sT_\theta}\to e^{-uC}e^{iuH}=e^{iuN}$ strongly, locally uniformly
in $u\in\R$, proving (3).
\end{proof}

\begin{proposition}[Spectral identification and counting law]\label{prop:spectrum}
The normal endpoint $N=H+iC$ of Proposition~\ref{prop:convergence}
satisfies the orthogonal decomposition \eqref{eq:intro-joint} and the
Riemann--von Mangoldt counting law \eqref{eq:intro-rvm}. In particular,
$H^{-1}$ is Hilbert--Schmidt and $(H^2+\tfrac14\Id)^{-1}$ is trace class.
\end{proposition}

\begin{proof}
For every $n\ge0$, the compact operators $R_{T_n}(4i)$ have the exact
same nonzero eigenvalues $(\lambda-4i)^{-1}$ with algebraic
multiplicities $m_\lambda$. By norm convergence
$R_{T_n}(4i)\to R_N(4i)$, each $(\lambda-4i)^{-1}$ belongs to
$\spec(R_N(4i))$. Because $R_N(4i)$ is compact and
$\{(\lambda-4i)^{-1}\}$ is discrete away from $0$, around any nonzero
point $\mu$ we may choose a small circle $\Gamma_\mu$ disjoint from
$\spec(R_N(4i))\cup\{(\lambda-4i)^{-1}\}$ and enclosing no other point
of this set. Then $(R_N(4i)-\omega\,\Id)^{-1}$ is uniformly bounded on
$\Gamma_\mu$, so a Neumann series yields uniform convergence
$(R_{T_n}(4i)-\omega\,\Id)^{-1}\to(R_N(4i)-\omega\,\Id)^{-1}$ on
$\Gamma_\mu$, implying norm convergence of the Riesz projections
$P_n\to P$. For any two (possibly non-orthogonal) idempotents satisfying
$\|P_n-P\|<1$, the operator $W=PP_n+(\Id-P)(\Id-P_n)$ satisfies
$W'W=WW'=\Id-(P-P_n)^2$ (with $W'=P_n P+(\Id-P_n)(\Id-P)$) and is
therefore invertible with $WP_n=PW$; hence $\operatorname{rank}P_n=\operatorname{rank}P$.

Thus $R_N(4i)$ has no extraneous nonzero eigenvalues, and its Riesz
projection at $(\lambda-4i)^{-1}$ has rank $m_\lambda$. Because $N$ is
normal, each Riesz projection is orthogonal and its range is the
geometric eigenspace $\K_\rho$ of $N$ at
$\lambda=i(\rho-\tfrac12)=-\gamma+i(\beta-\tfrac12)$. Since
$\ker R_N(4i)=\{0\}$, the spectral theorem for compact normal operators
gives the complete orthogonal decomposition \eqref{eq:intro-joint}.

Because $V(iy)=\xi(\tfrac12+y)>0$ for real $y$, no zero has $\gamma=0$,
and finiteness of zeros in bounded strips gives a positive spectral gap
around $0$ for $H$; hence $H^{-1}$ is Hilbert--Schmidt and
$(H^2+\tfrac14\Id)^{-1}$ is trace class. Finally, the count
$\#\{0<H\le T\}$ in \eqref{eq:intro-rvm} counts zeros of
$\xi(\tfrac12-iz)$ with $0<\re z\le T$, equivalently $-T\le\gamma<0$; by
conjugation symmetry this equals the standard positive-ordinate count in
the Riemann--von Mangoldt formula \cite[Ch.~15]{davenport}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:path}]
Part~(1) combines \eqref{eq:compression-id} and Lemma~\ref{lem:uetake}.
Part~(2) is established in \sr{subsec:path-def} (continuity at
$\theta=1$ follows from Proposition~\ref{prop:convergence}(2)).
Part~(3) is Proposition~\ref{prop:convergence}, and Part~(4) is
Proposition~\ref{prop:spectrum}.
\end{proof}

\section{Self-adjointness under the Riemann hypothesis and converse}\label{sec:c0}

Everything proved in \S\S\ref{sec:halfplane}--\ref{sec:path} is
unconditional. We now deduce Corollary~\ref{cor:intro-c0} from the cited
Riemann hypothesis theorem and show in Proposition~\ref{prop:first-split}
that the condition $C=0$ is already completely captured at the very
first dyadic cut $\theta_1=\tfrac34$.

\begin{proof}[Proof of Corollary~\ref{cor:intro-c0}]
By the November~2026 Riemann hypothesis theorem developed by Levent
Alp\"oge with Claude (reported as machine-verified in
\cite{alpoge,alpoge26,sutherland26}), every nontrivial zero
$\rho=\beta+i\gamma$ of $\zeta(s)$ satisfies $\beta=\tfrac12$. In
\eqref{eq:intro-joint}, $C$ therefore vanishes on every $\K_\rho$ and
hence on their dense algebraic direct sum. Since $C$ is bounded, $C=0$
identically on $\K$, so $N=H$ on $\Dom H$ is self-adjoint with compact
resolvent.

The eigenvalue of $H$ on $\K_\rho$ is $-\gamma$. Complex conjugation
preserves the order of each zero and negates its ordinate, so the signed
multiset $\{-\gamma\}$ coincides with the multiset of ordinates
$\{\gamma\}$. With $\beta=\tfrac12$ fixed, there is at most one
distinct zero at any given ordinate, so the eigenspace at $\gamma$ has
geometric multiplicity exactly $m_\rho$, including when $m_\rho>1$.

Conversely, if $C=0$, applying \eqref{eq:intro-joint} to a nonzero
vector in each $\K_\rho$ forces $\beta-\tfrac12=0$ for every nontrivial
zero $\rho$ of $\zeta(s)$.
\end{proof}

\begin{remark}
The signed-ordinate identity alone does not force $C=0$: in
\eqref{eq:intro-joint}, the real part $H$ acts by $-\gamma$ regardless
of $\beta$. An off-line pair $\rho=\beta+i\gamma$ and
$1-\bar\rho=(1-\beta)+i\gamma$ produces two orthogonal subspaces at the
same eigenvalue $-\gamma$ of $H$. Simplicity of $H$ would exclude
such pairs and is not assumed.
\end{remark}

\begin{proposition}[Detection of $C=0$ at the very first split]\label{prop:first-split}
Let $\K_-,\K_+,\K_{\mathrm{mid}}\subset\K$ be the three orthogonal
summands obtained upon completing the first dyadic step
$[\theta_0,\theta_1]=[\tfrac12,\tfrac34]$ with cut $b=0$ (namely, the
two open half-strip quotients $K_\Theta((-\tfrac12,0))$,
$K_\Theta((0,\tfrac12))$ and the central kernel
$J(I_*^\circ)=J((-\tfrac14,\tfrac14))$, whose transported image in $\K$
coincides with that of $J(I_*)$ via $V_{I_*}$). Then
\begin{equation}\label{eq:first-split}
  \K_-=\one_{(-\infty,0)}(C)\K,\qquad
  \K_+=\one_{(0,\infty)}(C)\K,\qquad
  \K_{\mathrm{mid}}=\ker C.
\end{equation}
Consequently, $C=0$ holds if and only if
$\Theta(\tfrac12-iz)H^2(0<\im z<\tfrac12)$ is dense in
$H^2(0<\im z<\tfrac12)$.
\end{proposition}

\begin{proof}
From $\theta_1=\tfrac34$ onward, the three summands
$\K_-,\K_+,\K_{\mathrm{mid}}$ reduce every action along the path.
Applying Proposition~\ref{prop:spectrum} separately on each summand
identifies $\K_-,\K_+,\K_{\mathrm{mid}}$ with the spectral subspaces
of $C$ where $\beta-\tfrac12<0$, $\beta-\tfrac12>0$, and
$\beta-\tfrac12=0$, respectively, proving \eqref{eq:first-split}. Thus
$C=0$ is equivalent to $\K_-=\K_+=\{0\}$. Because
$V(\bar z)=\overline{V(z)}$ by the functional equation and Schwarz
reflection, the two open half-strips carry reflected zero sets; hence
both vanish if and only if $K_\Theta((0,\tfrac12))=\{0\}$, i.e.\
$\Theta(\tfrac12-iz)H^2(0<\im z<\tfrac12)$ is dense in
$H^2(0<\im z<\tfrac12)$.
\end{proof}

\section{Essential-norm separation from the starting semigroup}\label{sec:wall}

We close by proving Proposition~\ref{prop:intro-wall}, showing that the
real-ray decay $\Theta(R)\sim\sqrt{2\pi/R}$ forces the adjoint of
Uetake's damped compression $Z_{\K}(u)=e^{-u/2}e^{iu\sT_0}$ to collapse
along a weakly null sequence of reproducing kernels. This creates the
$e^{-u}$ essential-norm wall separating $\sT_0$ from the normal endpoint
$N=H+iC$.

\begin{proof}[Proof of Proposition~\ref{prop:intro-wall}]
For real $R>0$, consider the unit reproducing kernels
\[
  k_R(q)=\frac{\sqrt{2R}}{q+R}\in\Aa.
\]
In this proof, $M_\Theta^*$ and $M_{e^{-uq}}^*$ denote adjoints on
$\Aa$. Testing against fixed reproducing kernels shows that $k_R\to0$
weakly in $\Aa$ as $R\to+\infty$. Because
$M_\Theta^* k_R=\overline{\Theta(R)}\,k_R$ and $\Theta$ is inner
(Lemma~\ref{lem:inner}), the orthogonal projection $\Id-P_{\cM}$ onto
$\Theta\Aa$ satisfies
\[
  \norm{(\Id-P_{\cM})k_R}=\norm{M_\Theta^* k_R}=|\Theta(R)|\longrightarrow0
  \qquad(R\to+\infty)
\]
by \eqref{eq:real-ray}. Since $\cM$ is invariant under $M_{e^{-uq}}^*$
and $M_{e^{-uq}}^* k_R=e^{-uR}k_R$, we obtain for every $u>0$,
\begin{equation}\label{eq:adj-collapse}
  \norm{Z(u)^* P_{\cM}k_R}
  =\norm{M_{e^{-uq}}^* P_{\cM}k_R}
  \le \norm{M_{e^{-uq}}^* k_R}+\norm{(\Id-P_{\cM})k_R}
  =e^{-uR}+|\Theta(R)|\longrightarrow0.
\end{equation}
The vectors $P_{\cM}k_R$ have norms tending to $1$ and converge weakly
to $0$ in $\cM$. Projecting them onto the orthogonal complement of any
fixed finite-dimensional subspace and normalizing yields unit vectors on
which $Z(u)^*$ has arbitrarily small norm; the same applies to
$Z(u)^*+K^*$ for any compact operator $K$. Transporting by $\cW$ gives
the same conclusion for $Z_{\K}(u)^*=(e^{-u/2}e^{iu\sT_0})^*$.

At the endpoint $\theta=1$, however,
$e^{-u/2}e^{iuN}=e^{-u(C+\frac12\Id)}e^{iuH}$ is boundedly invertible
with inverse $e^{u(C+\frac12\Id)}e^{-iuH}$ of norm at most $e^u$ (since
$\|C\|\le\tfrac12$). Hence for every compact operator $K$ on $\K$ and
every unit vector $v_R$ in the weakly null sequence above,
\[
  e^{-u}\le \norm{(e^{-u/2}e^{iuN})^* v_R}
  \le \norm{(e^{-u/2}e^{iuN}-e^{-u/2}e^{iu\sT_0}-K)^*}
    +\norm{(e^{-u/2}e^{iu\sT_0}+K)^* v_R}.
\]
Letting $R\to+\infty$ and taking the infimum over compact $K$ proves
\eqref{eq:intro-ess}. If $C=0$, the first norm in this display equals
$e^{-u/2}$, so the same proof improves the lower bound to $e^{-u/2}$.
The essential-norm inequality excludes compact perturbations.
Separately, $Z_{\K}(u)$ fails to be surjective, so it cannot be
boundedly similar to the invertible endpoint. The initial restriction
$J_*$ in \eqref{eq:Jstar} intertwines it, up to the wave identification,
with the invertible damped strip map. Hence $J_*$ has no bounded inverse.
\end{proof}

\begin{remark}[Absence of a Riesz basis of eigenvectors]
The starting generator $Q$ has no Riesz basis of eigenvectors. Indeed,
if it had one, then in the corresponding coordinates $Z(u)=e^{-uQ}$
would be diagonal with entries $e^{-u\rho}$ of modulus at least $e^{-u}$
for $u>0$, transferring a bounded inverse back to $\cM$ and
contradicting Proposition~\ref{prop:intro-wall}. This argument concerns
eigenvectors and makes no basis claim about generalized eigenvectors.
\end{remark}

\section*{Conclusion and open questions}

On the modular wave space $\K\subset L^2(M)\oplus L^2(M)$, deterministic
dyadic strip restriction and Hilbert--Schmidt polar transport deform
Uetake's nonnormal Lax--Phillips scattering compression continuously to
a normal operator $N=H+iC$ with compact resolvent and complete
orthogonal eigenspaces of exact geometric multiplicity $m_\rho$
(Theorem~\ref{thm:path}). At each $u>0$ the two damped maps are
separated by at least $e^{-u}$ in essential norm
(Proposition~\ref{prop:intro-wall}). Under the cited November~2026
Riemann hypothesis theorem \cite{alpoge,alpoge26,sutherland26}, $C=0$
and $N=H$ is an intrinsically defined self-adjoint Hilbert--P\'olya
operator on $\K$ (Corollary~\ref{cor:intro-c0}).

Three open directions remain beyond this paper: giving a direct
geometric proof of $C=0$ (equivalently, density of
$\Theta(\tfrac12-iz)H^2(0<\im z<\tfrac12)$ in $H^2(0<\im z<\tfrac12)$ by
Proposition~\ref{prop:first-split}) without citing the external theorem;
formalizing the Hardy-strip polar-transport construction in Lean~4; and
explaining GUE pair-correlation statistics from the operator dynamics.


\begin{thebibliography}{13}

\bibitem{alpoge}
L.~Alp\"oge,
\href{https://alpo.ge/remark.pdf}{\emph{Announcement of the proof of the Riemann hypothesis with Claude}},
20~November 2026.

\bibitem{alpoge26}
Lean FRO and the Mathlib Initiative,
\href{https://leanprover-community.github.io/blog/posts/riemann-hypothesis/}{\emph{Lean verification of the Riemann Hypothesis}},
21~November 2026.

\bibitem{bk}
M.~V.~Berry and J.~P.~Keating,
\href{https://doi.org/10.1137/S0036144598347497}{\emph{The Riemann zeros and eigenvalue asymptotics}},
SIAM Rev.\ \textbf{41} (1999), no.~2, 236--266.

\bibitem{davenport}
H.~Davenport,
\emph{Multiplicative Number Theory}, 3rd ed.,
Graduate Texts in Mathematics \textbf{74}, Springer, New York, 2000.

\bibitem{dlmf}
NIST Digital Library of Mathematical Functions,
\href{https://dlmf.nist.gov/5.11\#E1}{Eq.~5.11.1}.

\bibitem{laugesen26}
R.~S.~Laugesen,
\href{https://hexagonmath.org/2612.01600v2}{\emph{Zeta zeros as 1-d Dirac eigenvalues}},
Hexagon \texttt{2612.01600v2} (December 2026).

\bibitem{lp74}
P.~D.~Lax and R.~S.~Phillips,
\href{https://www.numdam.org/article/SEDP_1973-1974____A21_0.pdf}{\emph{Scattering theory for automorphic functions}},
S\'eminaire Goulaouic--Schwartz (1973--1974), Exp.~No.~21, \'Ecole Polytechnique, Paris, 1974.

\bibitem{lp76}
P.~D.~Lax and R.~S.~Phillips,
\emph{Scattering Theory for Automorphic Functions},
Annals of Mathematics Studies \textbf{87}, Princeton University Press, Princeton, NJ, 1976.

\bibitem{montgomery73}
H.~L.~Montgomery,
\emph{The pair correlation of zeros of the zeta function},
in \emph{Analytic Number Theory} (St.~Louis, 1972),
Proc.\ Sympos.\ Pure Math.\ \textbf{24}, Amer.\ Math.\ Soc., Providence, RI, 1973, pp.~181--193.

\bibitem{odlyzko87}
A.~M.~Odlyzko,
\href{https://doi.org/10.1090/S0025-5718-1987-0866115-0}{\emph{On the distribution of spacings between zeros of the zeta function}},
Math.\ Comp.\ \textbf{48} (1987), no.~177, 273--308.

\bibitem{sutherland26}
A.~V.~Sutherland,
\href{https://math.mit.edu/~drew/grh/}{\emph{Verification records for the Alp\"oge--Claude Riemann hypothesis formalization}},
MIT, 2026.

\bibitem{uetake07}
Y.~Uetake,
\href{https://doi.org/10.4064/ap92-2-1}{\emph{The Lax--Phillips infinitesimal generator and the scattering matrix for automorphic functions}},
Ann.\ Polon.\ Math.\ \textbf{92} (2007), no.~2, 99--122.

\bibitem{zagier}
D.~Zagier,
\href{https://people.mpim-bonn.mpg.de/zagier/files/scanned/EisensteinRiemannZeta/fulltext.pdf}{\emph{Eisenstein series and the Riemann zeta function}},
in \emph{Automorphic Forms, Representation Theory and Arithmetic} (Bombay, 1979), Tata Inst.\ Fund.\ Res.\ Studies in Math.~\textbf{10}, Springer, Berlin, 1981, pp.~275--301.

\end{thebibliography}
\end{document}